\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,top=2.85cm,bottom=2.85cm,left=3.05cm,right=3.05cm,heightrounded]{geometry}
\usepackage[T1]{fontenc}
\IfFileExists{infwarerr.sty}{}{\expandafter\def\csname ver@epstopdf-base.sty\endcsname{}}
\usepackage{amsmath,amsthm,array,tabularx,longtable,graphicx,url}
\usepackage{stix2}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{11pt plus 3pt minus 2pt}%
  \setlength{\belowdisplayskip}{11pt plus 3pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{7pt plus 2pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{9pt plus 2pt minus 1pt}%
}
\makeatletter
\let\orig@itemize\itemize
\def\itemize{\orig@itemize\setlength{\itemsep}{4pt plus 1pt}\setlength{\topsep}{8pt plus 2pt}}
\let\orig@enumerate\enumerate
\def\enumerate{\orig@enumerate\setlength{\itemsep}{4pt plus 1pt}\setlength{\topsep}{8pt plus 2pt}}

\def\section{\@startsection{section}{1}%
  \z@{2.2\linespacing\@plus\linespacing}{1.0\linespacing}%
  {\normalfont\large\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{1.5\linespacing\@plus.5\linespacing}{0.55\linespacing}%
  {\normalfont\normalsize\bfseries}}
\def\subsubsection{\@startsection{subsubsection}{3}%
  \z@{1.1\linespacing\@plus.4\linespacing}{0.35\linespacing}%
  {\normalfont\normalsize\itshape}}

\renewenvironment{proof}[1][\proofname]{\par
  \pushQED{\qed}%
  \normalfont\topsep10\p@\@plus3\p@\relax
  \trivlist
  \item[\hskip\labelsep\itshape #1\@addpunct{.}]\ignorespaces
}{%
  \popQED\endtrivlist\addvspace{6pt plus 2pt}%
}

\def\@settitle{\begin{center}\baselineskip17pt\Large\bfseries
  \@title\end{center}}
\def\@setauthors{\begin{center}\vspace{12pt}\normalsize\scshape
  Lucas Duchet-Annez\end{center}}
\makeatother

\newcommand{\toprule}{\noalign{\hrule height 0.9pt}\noalign{\vskip 4pt}}
\newcommand{\midrule}{\noalign{\vskip 3pt}\noalign{\hrule height 0.45pt}\noalign{\vskip 4pt}}
\newcommand{\bottomrule}{\noalign{\vskip 3pt}\noalign{\hrule height 0.9pt}}

\newcommand{\secguide}[1]{%
  \par\medskip\noindent{\small\emph{#1}}\par\bigskip\noindent\ignorespaces}

\newtheoremstyle{plainopen}
  {12pt plus 3pt minus 2pt}
  {11pt plus 3pt minus 2pt}
  {\itshape}
  {}
  {\bfseries}
  {.}
  {0.6em}
  {}
\newtheoremstyle{defopen}
  {12pt plus 3pt minus 2pt}
  {11pt plus 3pt minus 2pt}
  {\normalfont}
  {}
  {\bfseries}
  {.}
  {0.6em}
  {}

\theoremstyle{plainopen}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{defopen}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}

\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}

\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\Qb}{{\overline{\mathbf Q}}}
\newcommand{\Fb}{{\overline{\mathbf F}}}

\newcommand{\cM}{\mathcal M}

\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frac}{\operatorname{Frac}}

\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Fin}{\operatorname{Fin}}
\newcommand{\FLC}{\operatorname{FLC}}

\newcommand{\Frob}{\operatorname{Fr}}
\newcommand{\DM}{\operatorname{DM}}
\newcommand{\id}{\operatorname{id}}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\crys}{\mathrm{crys}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\et}{\mathrm{\acute{e}t}}

\newcommand{\perf}{\mathrm{perf}}
\newcommand{\adm}{\mathrm{adm}}
\newcommand{\ST}{\mathrm{ST}}

\begin{document}

\title[Fourth-Order Modifications and Limits of Frobenius Transport]{Fourth-Order Rank-Two Modifications and the Limits of Frobenius Transport}
\author{Lucas Duchet-Annez}
\thanks{ORCID: \texttt{0009-0000-3038-308X}}
\date{December 2026}

\begin{abstract}
We show that a single oriented cyclic fourth-order rank-two modification over a fixed affine graph coordinate $u = X - y$ intrinsically encodes the full signed Legendre elliptic moduli without any externally marked branch lines, and we determine the sharp arithmetic boundaries of independent Frobenius transport on the resulting varying elliptic families.

Over $R = \Z[1/138]$, normalizing a cyclic quotient $M$ invertible over $H[u]/u^4$ with invertible tangent at $u=0$ by truncated Schwarzian reduction yields a canonical cubic invariant $t = d - c^2$ and a residual $\mu_2$-torsor $P$, establishing an equivalence of groupoids between the open locus $t, t-1 \in \OO^\times$ and elliptic schemes equipped with ordered nonzero two-torsion (together with signed odd quotient correspondences and an extension to order-$m$ thickenings via the Schwarzian derivative $\frac{1}{6}S(f)$ when $(m-1)!$ is invertible, failing explicitly at $p=5, m=6$).

We establish a four-regime transport theorem on this moduli over multi-leg arithmetic $\delta$-supplies:
(1) on $p$-adically complete supplies ($p \ge 5, p \ne 23$), independent slot advances lift relative Frobenius uniquely to commuting finite-flat isomorphisms at every level $N$ prime to $p$, even between geometrically nonisogenous characteristic-zero curves ($t = [x]$ versus $t^p = [x^p]$);
(2) on connected multi-prime $\delta$-supplies carrying the branch-decorated conic $t = 3r^2,\; 1-t = -2s^2$ (a $\Q$-form of the modular curve $Y(4)$) with trivializable frame torsor and shift-invariant signs, the maximal constant geometric torsion is exactly $E[\gcd(4,N)]$, and place-indexed arrows $D_j \gamma_q$ ($\gamma_q \in \Gal(\Q(i,\sqrt{2},\sqrt{3})/\Q)$) compose across primes and commute across slots, unifying into one horizontal comparison when $q \equiv q' \pmod{24}$ (such as $5$ and $29$);
(3) two strictly separate global obstructions limit this transport—the one-map Weil-determinant congruence $p \equiv \ell \pmod N$ (bypassed by place-indexed arrows) and a stronger geometric inertia obstruction at $r_{i,0} = 0$ (shear $4 \bmod 8$) ruling out full level-$8$ comparison between independent translates even over $K\Qb$ with distinct place-indexed arrows; and
(4) at the residue prime $p$, the integral height-one crystalline Frobenius map survives on completed supplies, whereas at $(t,p) = (3,5)$ over $\Z_5$ explicit fifth-division-polynomial arithmetic ($\psi_5 \equiv 5(1-x) \pmod{25, x^2-2x-2}$) rules out both finite-flat $E[5]$-lifts and rational morphisms of lifted admissible prismatic Dieudonn\'e crystals specializing to special Frobenius.

Finally, we construct a connected Laurent overlap ring $T = D \cap e^{-1}(B)$ realizing exact full-untilt residues and Beauville--Laszlo patching (recording its nonzero infinitely divisible evaluation kernel and cut comaximality), and we give a canonical sign-independent matrix presentation for recovering ordered fourth-order stages from a composite together with a two-projector counterexample showing that stage peeling need not persist under a single-slot advance. We make no claim of unrestricted global absolute shtukas, a finite-cover equivalence on the enhanced jet or conic stacks, or reciprocity.
\end{abstract}

\maketitle

\clearpage
{\linespread{1.05}\selectfont\tableofcontents}
\clearpage

\section{Introduction}

\secguide{We state the guiding question left open by our earlier work on oriented four-line planes, formulate the main four-regime transport theorem (Theorem~A), credit classical and prior results explicitly, and fix all standing conventions and boundaries.}

\subsection{Motivation: from marked four-line planes to single cyclic modifications}

In~\cite{DuchetAnnez2026Witness}, we established two halves of a relative arithmetic framework for rank-two modifications over $R_0 = \Z[1/23]$ and $R = R_0[1/6] = \Z[1/138]$: first, a cosimplicial primitive-witness presentation $C_\bullet(I)$ supporting two-step Beauville--Laszlo integral patching, commuting slot pullbacks on cartesian families, coherent small-germ finite covers $\Fin_{\mathrm{cont}}(\Pi^I)$, and an intrinsic classification of bounded rank-two polynomial modifications $fM \subseteq L \subseteq M$ by operator triples $(Q,T,b)$ without assuming a splitting; second, over an oriented rank-two bundle $V$ equipped with \emph{four externally ordered pairwise transverse lines} $L_1,L_2,L_3,L_4$, the $\mu_2$-twisted Legendre elliptic scheme $E_P = P \times^{\mu_2} E$ together with its polarized sign obstruction at $(\Z_5,(5)), t=2$ and its supersingular-safe Laurent-cocycle linear Frobenius transport $\Frob^*(V/L_1) \to V$.

Two immediate structural questions arise from~\cite{DuchetAnnez2026Witness}:
\begin{enumerate}
  \item \emph{Can a single intrinsic rank-two modification replace an externally supplied four-line marking?} That is, rather than postulating four transverse subbundles of $V$, does a single cyclic modification of bounded order along a fixed graph coordinate $u = X - y$ already determine the signed elliptic scheme $E_P$ and its ordered two-torsion?
  \item \emph{Once varying elliptic schemes arise from moving jets over multi-leg $\delta$-supplies, what are the exact reach and limits of independent Frobenius transport?} Specifically: what lifts on $p$-adically complete supplies away from $p$; what descends horizontally on a \emph{connected} multi-prime domain carrying independently varying jets; where does horizontal torsion transport terminate and why; and what happens at the residue prime $p$ itself between bare crystalline cohomology, finite flat $p$-torsion, and lifted admissible prismatic Dieudonn\'e crystals?
\end{enumerate}

This paper gives sharp, complete answers to both questions. A single oriented cyclic fourth-order modification in a fixed affine graph coordinate $u = X - y$ with invertible tangent at $u = 0$ canonically normalizes by truncated Schwarzian reduction to a kernel line
\[
  L(u) \;=\; \langle a + (u + t u^3) b_1 \rangle \;\subset\; V \otimes_H H[u]/(u^4),
  \qquad t \;=\; d - c^2,
\]
with a residual $\mu_2$-torsor $P$ of adapted volume frames. On the open locus $t, t-1 \in H^\times$, this relative groupoid is equivalent to the groupoid of elliptic schemes with ordered nonzero two-torsion (Theorem~\ref{thm:fourth-order-equiv}), carrying signed odd quotient correspondences and extending to order-$m$ thickenings via the Schwarzian derivative $\frac{1}{6} S(f)$ when $(m-1)!$ is invertible (Theorem~\ref{thm:higher-order-thickening}).

On this varying cyclic-jet moduli, independent Frobenius transport exhibits a clean \textbf{four-regime boundary}, summarized in Figure~\ref{fig:four-regimes} and Theorem~A below.

\begin{figure}[htbp]
  \centering
  \setlength{\unitlength}{1bp}%
  \begin{picture}(420,224)(0,0)
    \put(0,0){\includegraphics{figures/fig_four_regimes.pdf}}
    \put(210,202){\makebox(0,0){\footnotesize Cyclic 4th-order jet $L(u)=\langle a+(u+tu^3)b_1\rangle$ \;\;$\overset{\sim}{\longleftrightarrow}$\;\; Signed Legendre curve $(E_P, E_P[2])$}}
    \put(104,156){\makebox(0,0){\scriptsize\textbf{I. Completed Prime-to-$p$ Transport (\S 3)}}}
    \put(104,134){\makebox(0,0){\scriptsize Unique Henselian lift $E_t[N] \xrightarrow{\sim} E_{\sigma t}[N]$}}
    \put(104,119){\makebox(0,0){\scriptsize All $p \nmid N$; commutes across slots}}
    \put(104,104){\makebox(0,0){\scriptsize Works for nonisogenous $t=[x]$ vs.\ $t^p$}}
    \put(316,156){\makebox(0,0){\scriptsize\textbf{II. Connected Horizontal Level $4$ (\S 4)}}}
    \put(316,134){\makebox(0,0){\scriptsize Conic $3r^2 - 2s^2 = 1$ ($\Q$-form of $Y(4)$)}}
    \put(316,119){\makebox(0,0){\scriptsize Max.\ constant torsion $= E[\gcd(4,N)]$}}
    \put(316,104){\makebox(0,0){\scriptsize Commuting arrows $D_j\gamma_q$; unifies $5, 29$}}
    \put(104,68){\makebox(0,0){\scriptsize\textbf{III. Global Obstructions (\S 4)}}}
    \put(104,46){\makebox(0,0){\scriptsize One-map Weil det.: $p \equiv \ell \pmod N$}}
    \put(104,31){\makebox(0,0){\scriptsize Stronger inertia at $r_{i,0}=0$: shear $4\bmod 8$}}
    \put(104,16){\makebox(0,0){\scriptsize Blocks full level $8$ even over $K\Qb$}}
    \put(316,68){\makebox(0,0){\scriptsize\textbf{IV. Residue Prime Dichotomy (\S 5)}}}
    \put(316,46){\makebox(0,0){\scriptsize Height-1 crystalline $F$ survives integrally}}
    \put(316,31){\makebox(0,0){\scriptsize At $t=3, p=5$: $\psi_5 \equiv 5(1-x)\pmod{25,P}$}}
    \put(316,16){\makebox(0,0){\scriptsize Blocks finite-flat $E[5]$ \& rat.\ $\DM^\adm$ lift}}
  \end{picture}
  \caption{The four-regime structure of Frobenius transport on the cyclic fourth-order modification moduli. Solid borders (top) indicate positive transport theorems; dashed borders (bottom) indicate sharp structural obstructions.}
  \label{fig:four-regimes}
\end{figure}

\subsection{Statement of main results}

Fix $R_0 = \Z[1/23]$ and $R = R_0[1/6] = \Z[1/138]$. Recall from~\cite{DuchetAnnez2026Witness} that a \emph{test algebra} over $R_0$ is a nonzero $\Z$-torsion-free $R_0$-algebra $H$ with a ring automorphism $\sigma$ satisfying $\sigma(h) \equiv h^p \pmod{pH}$ for every retained prime $p \ne 23$ (with $\delta_p(h) = (\sigma(h)-h^p)/p$); a \emph{supply} equips $(H,\sigma)$ with finitely many bilateral $\sigma$-orbits of primitive regular nonunits $y$ satisfying $(p,y,\delta_p y) = H$ for all retained $p$; and an $I$-marked supply selects a tuple $(y_i)_{i\in I}$. On a slot with mark $y$, write $u = X - y$ for the fixed affine graph coordinate.

\medskip
\noindent\textbf{Theorem~A (Main Transport and Obstruction Theorem; \S\S\ref{sec:fourth-order}--\ref{sec:residue-prime}).}
\emph{Work over $R = \Z[1/138]$ (or a further localization $\Z_{(P)}$ at a nonempty finite set $P$ of primes $p \ge 5, p \ne 23$). Consider oriented finite projective rank-two bundles $V$ equipped with cyclic fourth-order modifications $L \subset V[X]$ whose quotient $M = V[X]/L$ is invertible over $H[u]/(u^4)$, generated over $H[u]/(u^4)$ by $b \colon V \to M$, and whose kernel line $L(u) \subset V \otimes_H H[u]/(u^4)$ has invertible tangent $L(0) \xrightarrow{\sim} V/L(0)$ at $u=0$, with constant volume-preserving plane isomorphisms.}
\begin{enumerate}
  \item \emph{\textbf{Signed elliptic equivalence (\S\ref{sec:fourth-order}).} Truncated Schwarzian normalization extracts a canonical scalar $t = d - c^2 \in H$ and a $\mu_2$-torsor $P$ of adapted volume frames in which $L(u) = \langle a + (u + t u^3) b_1 \rangle$. On the open locus $t, t-1 \in H^\times$, this relative groupoid over a fixed position is equivalent to the groupoid of elliptic schemes with ordered nonzero two-torsion, sending $(t,P)$ to the $\mu_2$-twist $E_P$ of $z^2 = (t-1)w(w-1)(w-t)$, carrying signed odd quotient correspondences, and extending on order-$m$ cyclic stages ($m \ge 4$) to a thickened elliptic scheme over $H[v]/(v^{m-3})$ via $\frac{1}{6} S(f)$ (invertible when $(m-1)! \in H^\times$, failing explicitly at $p=5, m=6$).}
  \item \emph{\textbf{Completed prime-to-$p$ transport and generic nonisogeny (\S\ref{sec:completed-transport}).} Over $p$-adically complete supplies ($p \ge 5, p \ne 23$), independent slot advances $\sigma_i$ induce canonical commuting isomorphisms of finite flat group schemes $E_{i}[N] \xrightarrow{\sim} (\sigma_i^* E_i)[N]$ at every level $N$ prime to $p$, reducing modulo $p$ to relative Frobenius on the moving factor and identity on spectators, compatible with odd Hecke quotients and record repetition. Over $H = W(\F_p(x)^{\perf})$ with $y = p$ and $t = [x]$, this comparison holds between curves $E_{[x]}$ and $E_{[x^p]}$ that are geometrically nonisogenous in characteristic zero.}
  \item \emph{\textbf{Connected horizontal level-$4$ transport and exact torsion ceiling (\S\ref{sec:connected-transport}).} Over a connected $\delta$-supply carrying independent copies of the branch-decorated conic $t = 3r^2,\; 1-t = -2s^2$ ($r, s$ units, a $\Q$-form of the modular curve $Y(4)$) with trivializable frame torsor and shift-invariant sign changes, the maximal constant torsion over $K\Qb$ is exactly $A_N = E[\gcd(4,N)]$. For every prime $q \in P$, an explicit Galois-twisted arrow $D_j \gamma_q$ ($\gamma_q \in \Gal(\Q(i,\sqrt{2},\sqrt{3})/\Q)$) descends over the connected domain, reduces modulo $q$ to relative Frobenius (on active slots via Witt Frobenius and on foreign slots via the constant $\F_q$-fibre $(1,1)$), multiplies across primes, commutes across slots, and yields a single common comparison whenever primes share the same tag modulo $24$ (e.g.\ $q = 5$ and $29$).}
  \item \emph{\textbf{Weil-determinant vs.\ level-$8$ geometric inertia obstructions (\S\ref{sec:connected-transport}).} A single unchanged level-$N$ comparison specializing to Frobenius at two distinct primes $p, \ell$ forces $p \equiv \ell \pmod N$ via the Weil pairing (bypassed by place-indexed arrows). Strictly more strongly, at the valuation $r_{i,0} = 0$ on the conic function field, the Tate period has order $4$ and induces a nonscalar inertia shear $4 \bmod 8$ on $E[8]$ while the advanced factor has good reduction; hence no horizontal—even projective—level-$8$ comparison exists between independent translates over $K\Qb$, even allowing distinct place-indexed arrows.}
  \item \emph{\textbf{Residue-prime dichotomy (\S\ref{sec:residue-prime}).} At the residue prime $p$, the contravariant crystalline comparison yields an integral height-one Frobenius map $F \colon \sigma^* H^1_\dR(E/A) \to H^1_\dR(E/A)$ on completed supplies. By contrast, at the stationary point $H = \Z_5$, $y = 5$, $t = 3$ ($r = s = 1$), no homomorphism of finite flat group schemes on $E[5]$ lifts special Frobenius, and no rational morphism in $\End_{\DM^\adm(\Z_5)}(\cM(E[5^\infty]))[1/5]$ of the lifted admissible prismatic Dieudonn\'e crystal specializes to special Frobenius.}
\end{enumerate}

In addition, \S\ref{sec:overlaps-peeling} establishes two supporting integral infrastructure theorems with explicit structural boundaries:

\medskip
\noindent\textbf{Theorem~B (Full-untilt Laurent overlap and ordered stage peeling; \S\ref{sec:overlaps-peeling}).}
\begin{enumerate}
  \item \emph{Over $R = \Z_{(P)}$, allowing division by marks inside a rational Laurent domain $D$ before intersecting with the preimage of $B = \prod_{p\in P} B_p$ produces a connected domain $T = D \cap e^{-1}(B)$ with commuting slot shifts, exact full-untilt quotients $T/p^n \cong B_p/p^n$ and $T/f^n \cong B/e(f)^n$, and effective Beauville--Laszlo patching across translated punctures—at the explicit cost of a nonzero infinitely divisible evaluation kernel ($Z_{p,0,0} \in \ker e$) and pairwise comaximality of distinct prime marks on the cut.}
  \item \emph{On ordered chains of fourth-order cyclic modifications, the sign-invariant normalized matrix $C(u) = \left(\begin{smallmatrix} 1 & 0 \\ u + t u^3 & u^4 \end{smallmatrix}\right)$ canonically identifies intermediate interfaces without choosing frames, and the composite $L \subset M$ recovers each stage via $L_1 = L + u_1^4 M$ whenever the remaining quotient modulo $u_1^4$ is locally free of rank one over $H[u_1]/(u_1^4)$. However, an explicit two-projector pair on distinct slots shows that this peeling condition need not persist under a single-slot advance away from the cut.}
\end{enumerate}

\subsection{Credit to prior publications and primary literature}
\label{subsec:credit}

Several classical ingredients enter our constructions and proofs; we credit them explicitly so that the genuinely new arithmetic claims stand out cleanly:

\begin{itemize}
  \item \emph{Prior papers by the author.} Our companion paper~\cite{DuchetAnnez2026Witness} (\texttt{hexagon:2612.11144v1}, §§2--8) established primitive witness descent, two-step Beauville--Laszlo integral patching, coherent small-germ covers $\Fin_{\mathrm{cont}}(\Pi^I)$ (refining the big-\'etale position topos of~\cite[\S 7]{DuchetAnnez2026Obs}, \texttt{2612.10479v1}), unsplit operator jets $(Q,T,b)$, the signed elliptic scheme $E_P$ built from \emph{four externally marked lines}, the $(\Z_5,(5)), t=2$ sign obstruction, and the supersingular-safe Laurent-cocycle linear Frobenius. The present paper uses~\cite{DuchetAnnez2026Witness} as its foundation without repeating its proofs; none of the results of Theorems~A--B appear in~\cite{DuchetAnnez2026Witness}, \cite{DuchetAnnez2026Obs}, or the one-leg Nygaard-filtered prismatization~\cite{DuchetAnnez2026Nygaard} (\texttt{2612.06245v3}).
  \item \emph{Classical Schwarzian normalization.} Reducing a formal power series $f(u) = u + c u^2 + d u^3 + \cdots$ by a fractional linear transformation $f/(1 - \lambda f)$ to kill the quadratic term and obtain $t = d - c^2$ (and more generally $T(v) = \frac{f'''(v)}{6f'(v)} - (\frac{f''(v)}{2f'(v)})^2 = \frac{1}{6} S(f)(v)$) is classical projective normal-form / Schwarzian geometry. What is new in \S\ref{sec:fourth-order} is applying it integrally over arbitrary $\Z[1/138]$-rings with nilpotents to identify the cyclic fourth-order Cartier modification groupoid with ordered two-torsion elliptic moduli, retaining the residual $\mu_2$-torsor $P$ and exhibiting the exact characteristic-$5$ breakdown of higher-order recovery at $m=6$.
  \item \emph{Modular curves $X(2)/X(4)$, Legendre monodromy, and Yelton~\cite{Yelton2018}.} The open conic $C^\circ \colon 3r^2 - 2s^2 = 1$ ($rs \ne 0$) mapping to $Y(2) = \PP^1_t \setminus \{0,1,\infty\}$ via $t = 3r^2$, $1 - t = -2s^2$ is classically a \textbf{$\Q$-form of the modular curve $Y(4)$} (genus $0$, $6$ cusps, degree-$4$ Galois $(\Z/2)^2$-cover of $Y(2)$). The radical formulas $(e + AB, AB(A+B))$ for $4$-torsion, the fact that $E[4]$ becomes constant over $Y(4)_{\Q(i,\sqrt{2},\sqrt{3})}$, and the fact that $8$-division fields require additional square roots with nontrivial $\Gamma(4)$-monodromy are classical results recalled and extended to $8$-division fields by Yelton~\cite{Yelton2018}. We do \emph{not} advertise these modular-curve facts as independent discoveries; our new contribution is embedding this $Y(4)$-twist into connected multi-prime $\delta$-supplies and Laurent overlap rings of independently varying fourth-order modifications to obtain commuting place-indexed horizontal level-$4$ transport and to prove that $\Gamma(4)$-inertia imposes a strict level-$8$ barrier even after allowing distinct prime-indexed arrows.
  \item \emph{Serre--Tate lifting and prismatic Dieudonn\'e theory.} By Serre--Tate deformation theory~\cite{Katz1981} and the equivalence of Ansch\"utz--Le~Bras~\cite{AnschutzLeBras2023}, a non-canonical ordinary elliptic lift over the unramified ring $W(\Fb_p)$ admits no non-scalar endomorphism or isogeny lifting Frobenius (since $\mu_{p^\infty}(W(\Fb_p)) = \{1\}$). Our contribution in \S\ref{sec:residue-prime} is exhibiting an explicit elementary division-polynomial witness ($\psi_5 \equiv 5(1-x) \pmod{25, P}$, using Silverman~\cite{Silverman2009} and Debry~\cite{Debry2014}) right at the base point $t=3, p=5$ ($r=s=1$) of the very conic family where completed prime-to-$p$ and horizontal level-$4$ transport succeed.
  \item \emph{Other foundational references.} We use Stacks Project~\cite{StacksProject} (Tag~\texttt{09ZL} for finite \'etale lifting over henselian pairs; More on Algebra for non-Noetherian Beauville--Laszlo patching~\cite{BeauvilleLaszlo1995}), Katz--Mazur~\cite{KatzMazur1985} for finite flat elliptic quotients and Tate curves, Serre~\cite{SerreLocalFields} for strict $p$-rings, Berthelot--Breen--Messing~\cite{BerthelotBreenMessing1982} and Bhatt--Scholze~\cite{BhattScholze2022} for crystalline/prismatic comparisons.
\end{itemize}

\subsection{Conventions and explicit scope boundaries}

We record four strict boundaries maintained throughout:
\begin{enumerate}
  \item \emph{Variance.} Finite flat torsion groups $E[N]$ and Tate modules are \emph{covariant} under isogenies and relative Frobenius; first de~Rham, crystalline, and prismatic cohomology ($H^1_\dR$, $H^1_\crys$, $H^1_\Delta$) and the Dieudonn\'e functor $\cM(-)$ of~\cite{AnschutzLeBras2023} are \emph{contravariant}.
  \item \emph{Coordinate and determinant recipes.} The equivalence of \S\ref{sec:fourth-order} depends on the fixed affine graph coordinate $u = X - y$, constant volume-preserving plane automorphisms, and the determinant-one twist $d = t - 1$; no intrinsic uniqueness claim is made for those choices.
  \item \emph{Observation covers on enhanced moduli.} The finite locally constant category $\Fin_{\mathrm{cont}}(\Pi^I)$ of~\cite{DuchetAnnez2026Witness,DuchetAnnez2026Obs} holds on the original position observation rows; it does \emph{not} compute all finite \'etale covers of the enhanced fourth-order jet stack or the conic family, where the frame torsor $P$ and the quadratic cover $\sqrt{r}$ supply nontrivial extra geometric covers (\S\ref{subsec:enhanced-covers} and \S\ref{subsec:level8-obstruction}).
  \item \emph{No unrestricted shtukas or reciprocity.} We make no claim of constructing general global multi-leg absolute shtukas over $\Spec\Z$, reconstructing arbitrary weak closings, obtaining an all-level horizontal tower on varying families, or establishing arithmetic reciprocity.
\end{enumerate}

\begin{table}[htbp]
  \centering
  \caption{Summary of transport regimes, hypotheses, and negative boundaries across the paper.}
  \label{tab:regimes}
  \renewcommand{\arraystretch}{1.28}
  \small
  \begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.65cm}>{\raggedright\arraybackslash}p{2.15cm}>{\raggedright\arraybackslash}p{4.10cm}>{\raggedright\arraybackslash}X@{}}
    \toprule
    \textbf{Result} & \textbf{Base / domain} & \textbf{Standing hypotheses} & \textbf{Exact outcome vs.\ limit} \\
    \midrule
    Cyclic 4th-order equivalence (\S\ref{sec:fourth-order}) & $R = \Z[1/138]$ & Fixed coordinate $u=X-y$, invertible tangent, $t, t-1 \in \OO^\times$. & Groupoid equiv.\ with $(E_P, E_P[2])$; odd quotients; order-$m$ recovery needs $(m-1)! \in \OO^\times$ (fails at $p=5, m=6$). \\
    Completed prime-to-$p$ (\S\ref{sec:completed-transport}) & $p$-complete supplies ($p \ge 5, p \ne 23$) & Henselian pair $(H, pH)$, $p \nmid N$, scalar extension along $\sigma_i$. & Unique commuting lifts $E_t[N] \xrightarrow{\sim} E_{\sigma t}[N]$; works across nonisogenous $t=[x]$ vs.\ $t^p$; $P$ gives extra cover. \\
    Connected level-$4$ \& inertia (\S\ref{sec:connected-transport}) & Connected $\delta$-supply over $\Z_{(P)}$ & Conic $t=3r^2, 1-t=-2s^2$ ($\Q$-form of $Y(4)$), trivializable $P$, shift-invariant signs. & Max.\ constant torsion $E[\gcd(4,N)]$; commuting arrows $D_j\gamma_q$; Weil det.\ $p \equiv \ell \pmod N$; inertia blocks level $8$ over $K\Qb$. \\
    Residue prime $p$ (\S\ref{sec:residue-prime}) & $p$-complete supplies; $(\Z_5, (5))$ at $t=3$ & Smooth elliptic lift $E/W(S)$; Ansch\"utz--Le~Bras $\DM^\adm(\Z_5)$. & Height-1 crystalline $F$ survives integrally; at $(3,5)$, no finite-flat $E[5]$ lift and no rational $\DM^\adm$ lift. \\
    Laurent overlap \& peeling (\S\ref{sec:overlaps-peeling}) & $T = D \cap e^{-1}(B)$ over $\Z_{(P)}$ & $\xi_p$-complete/separated $B_p$; ordered 4th-order chains with $C(u)$. & Exact $T/f^n = B/e(f)^n$ and B--L patching, but nonzero divisible $\ker e$ and cut comaximality; peeling breaks under motion ($h \to 0$). \\
    \bottomrule
  \end{tabularx}
\end{table}

\section{Cyclic Fourth-Order Modifications and Signed Elliptic Moduli}
\label{sec:fourth-order}

\secguide{We normalize a cyclic fourth-order rank-two modification in a fixed affine graph coordinate $u = X - y$ via truncated Schwarzian reduction, prove the groupoid equivalence with elliptic schemes carrying ordered nonzero two-torsion and signed odd quotient correspondences, and treat higher-order thickenings $m \ge 4$ alongside literal coordinate scaling.}

\subsection{Truncated Schwarzian normalization and the groupoid equivalence}

Work over $R = \Z[1/138]$ (inverting $2$, $3$, and $23$). Let $H$ be an $R$-algebra with a fixed marked section $y \in H$, and set $u = X - y$ and $B_4 = H[u]/(u^4)$. Let $V$ be an oriented rank-two finite projective $H$-module (equipped with a volume form $\mathrm{vol} \colon \det V \xrightarrow{\sim} H$).

Consider a bounded rank-two polynomial modification $u^4 V[X] \subseteq L \subseteq V[X]$ in the sense of~\cite[\S 5]{DuchetAnnez2026Witness} whose quotient $M = V[X]/L$ is an invertible $B_4$-module generated over $B_4$ by the constant map $b \colon V \to M$. Equivalently, $L$ is determined by the kernel line subbundle
\[
  L(u) \;=\; \ker\bigl(V \otimes_H B_4 \twoheadrightarrow M\bigr) \;\subset\; V \otimes_H B_4.
\]
We impose the open \emph{invertible-tangent condition} at $u = 0$: writing $L(0) \subset V$ for the reduction modulo $u$, the first-order derivative of $L(u)$ at $u=0$ (sending a lift $v_0 + u v_1 + \cdots \in L(u)$ of $v_0 \in L(0)$ to $v_1 \bmod L(0)$) is an isomorphism $L(0) \xrightarrow{\sim} V/L(0)$. Morphisms in this relative groupoid are \emph{constant} (i.e.\ $u$-independent) volume-preserving isomorphisms of $V$ carrying one kernel line to the other.

\begin{theorem}[Fourth-order cyclic jets and ordered two-torsion elliptic moduli]
\label{thm:fourth-order-equiv}
Keep the setting above over any $R$-algebra $H$.
\begin{enumerate}
  \item \emph{Truncated Schwarzian normalization.} Every oriented cyclic fourth-order modification with invertible tangent canonically determines a scalar $t \in H$ and a finite \'etale $\mu_2$-torsor $P \to \Spec H$ of \emph{normalized volume frames} $(a, b_1)$ in which
  \begin{equation}
    \label{eq:normalized-line}
    L(u) \;=\; \bigl\langle a + (u + t u^3) b_1 \bigr\rangle \;\subset\; V \otimes_H H[u]/(u^4).
  \end{equation}
  All such modifications have characteristic polynomial $(X - y)^4$ and the same regular nilpotent Jordan block on $M$ after centering by $y$.
  \item \emph{Groupoid equivalence.} On the open locus where $t$ and $t - 1$ are units in $H$, the relative groupoid of oriented cyclic fourth-order modifications (with fixed position $y$) is equivalent to the groupoid of elliptic schemes $E \to \Spec H$ equipped with an ordered triple of pairwise distinct nonzero two-torsion sections (keeping all isomorphisms, including $[-1]$). Under this equivalence, $(t, P)$ corresponds to the $\mu_2$-twist $E_P = P \times^{\mu_2} E_t$ by inversion of the smooth elliptic scheme
  \begin{equation}
    \label{eq:signed-legendre}
    E_t \colon\; z^2 \;=\; (t - 1)\, w(w - 1)(w - t)
  \end{equation}
  pointed at infinity, and $H^1_\dR(E_P/H)$ identifies functorially and volume-preservingly with $V$.
  \item \emph{Signed odd quotient correspondences.} For any finite locally free subgroup $K \subset E_P$ of odd order $n$, the quotient $q \colon E_P \to E_P/K$ transports the ordered two-torsion isomorphically and therefore induces a canonical signed morphism of cyclic fourth-order modifications, compatible with composition, duals (with composites $[n]$), prime-to-$n$ level transport (where the dual returns a level-$N$ basis scaled by the diamond $n$), and simultaneous base change across all retained primes.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), Zariski locally on $\Spec H$, pick a generator $a$ of $L(0)$ and a lift $b_0 \in V$ of its invertible tangent image in $V/L(0)$. Since $L(u)$ reduces to $\langle a \rangle$ modulo $u$ with tangent $b_0 \bmod L(0)$, there are unique $c, d \in H$ such that
\[
  L(u) \;=\; \bigl\langle a + f(u) b_0 \bigr\rangle, \qquad f(u) \;=\; u + c u^2 + d u^3 \;\in\; H[u]/(u^4).
\]
Replacing the lift $b_0$ by $b_1 = b_0 + \lambda a$ ($\lambda \in H$) writes $a + f(u) b_0 = (1 - \lambda f(u)) a + f(u) b_1$, changing the slope $f(u)$ to
\[
  \frac{f(u)}{1 - \lambda f(u)} \;=\; u + (c + \lambda) u^2 + (d + 2c\lambda + \lambda^2) u^3 \;\pmod{u^4}.
\]
There is a unique choice killing the quadratic coefficient, namely $\lambda = -c$, which leaves the cubic coefficient
\begin{equation}
  \label{eq:t-invariant}
  t \;=\; d - c^2 \;\in\; H.
\end{equation}
Note that this truncated Schwarzian calculation uses only ring operations and works over arbitrary $R$-algebras with nilpotents. If $a$ is replaced by $\alpha a$ ($\alpha \in H^\times$), its tangent image scales by $\alpha$, so any lift $b_0$ scales by $\alpha$ modulo $L(0)$; by uniqueness of the quadratic-killing lift $b_1$, the normalized pair $(a, b_1)$ rescales simultaneously to $(\alpha a, \alpha b_1)$, leaving $t$ invariant. Imposing $\mathrm{vol}(a \wedge b_1) = 1$ requires $\alpha^2 = \mathrm{vol}(a \wedge b_1)^{-1}$, which is solvable finite \'etale locally since $2 \in R^\times$ and cuts out the $\mu_2$-torsor $P$ of adapted volume frames $(a, b_1)$ satisfying~\eqref{eq:normalized-line}. Conversely, any pair $(t, P)$ reconstructs $V$ and $L(u)$ by twisting the standard model $\langle e_1 + (u + t u^3) e_2 \rangle$ by $P$ via simultaneous negation, and constant volume isomorphisms of modifications correspond bijectively to torsor isomorphisms at equal $t$. Since $M$ is free of rank one over $H[u]/(u^4)$, multiplication by $u = X - y$ is a regular nilpotent Jordan block of size $4$ locally, with characteristic polynomial $(X - y)^4$.

For~(2), we prove that both groupoids—the cyclic fourth-order open locus $t, t-1 \in H^\times$ and the groupoid of elliptic schemes with ordered nonzero two-torsion—identify canonically with the groupoid of pairs $(t, P)$ consisting of a unit $t$ with $t - 1 \in H^\times$ and a $\mu_2$-torsor $P$. For cyclic fourth-order modifications, this was just established in~(1) (equivalently, sending $(a, b_1)$ to the oriented four-line configuration $(a, b_1, a+b_1, ta+b_1)$ of~\cite[\S 6]{DuchetAnnez2026Witness}).

Conversely, let $E \to \Spec H$ be an elliptic scheme with ordered pairwise distinct nonzero two-torsion sections $P_1, P_2, P_3$. Taking the quotient $E \to E/[-1] \cong \PP^1_H$ (since $2 \in H^\times$, locally a Weierstrass equation exhibits $E$ as a double cover of $\PP^1_H$ branched along the four disjoint sections $0, P_1, P_2, P_3$) yields a unique projective coordinate $w$ on $\PP^1_H$ sending $(0, P_1, P_2)$ to $(\infty, 0, 1)$, and the image of $P_3$ defines $t \in H^\times$ with $t - 1 \in H^\times$. Completing the square and factoring at the labelled roots shows that Zariski locally $E$ is given by $z^2 = u_0\, w(w-1)(w-t)$ for a unit $u_0 \in H^\times$, which becomes isomorphic to the reference curve $E_t \colon z^2 = (t-1)w(w-1)(w-t)$ after extracting a square root of $u_0/(t-1)$ finite \'etale locally. Any automorphism of $E$ fixing $(0, P_1, P_2, P_3)$ acts trivially on $E/[-1] = \PP^1_H$ and hence acts on the odd line bundle $\OO_{\PP^1}(-2)$ of the double cover by a scalar $\varepsilon$ satisfying $\varepsilon^2 = 1$ (by regularity of the branch polynomial), even over nonreduced bases. Thus the sheaf $\underline{\mathrm{Isom}}_{\mathrm{ord}}(E_t, E)$ of label-preserving isomorphisms is a $\mu_2$-torsor $P$, and evaluation $P \times^{\mu_2} E_t \xrightarrow{\sim} E$ gives the inverse equivalence! By~\cite[Thm.~6.2]{DuchetAnnez2026Witness}, the pole frame $(\omega = dw/(2z),\, \varepsilon^{-1}\eta_{\mathrm{coc}})$ (lifting the Laurent class $h = z/w$) changes sign under $[-1]$ and descends across $P$ to a functorial volume-preserving isomorphism $H^1_\dR(E_P/H) \xrightarrow{\sim} V$ sending the Hodge line to $L(0)$.

For~(3), let $K \subset E_P$ be a finite locally free subgroup of odd order $n$. By the finite flat quotient theorem for elliptic schemes~\cite[Ch.~2]{KatzMazur1985}, the quotient $q \colon E_P \to E_P/K$ is a degree-$n$ isogeny of elliptic schemes. Since $n$ is odd, $q$ induces an isomorphism $E_P[2] \xrightarrow{\sim} (E_P/K)[2]$, transporting the ordered two-torsion canonically and yielding a target cyclic modification via~(2) (with its intrinsic target torsor, without choosing between opposite signs to a separately framed target). For a second odd subgroup $J \subset E_P/K$, the universal property of quotients identifies $(E_P/K)/J \cong E_P/q^{-1}(J)$ uniquely, giving associativity and commuting squares for coprime kernels. The dual isogeny $q^\vee$ satisfies $q^\vee \circ q = [n]$ and $q \circ q^\vee = [n]$, inducing adjoint pullbacks on first cohomology integrally without inverting $n$ by principal polarization. At full level $N$ invertible in $H$ with $(N, n) = 1$, $q$ transports a level-$N$ basis $\alpha$ to $q(\alpha)$ (raising the Weil pairing to the $n$-th power), and $q^\vee$ returns $q^\vee(q(\alpha)) = n\alpha$ (the scalar diamond $n$).
\end{proof}

\begin{remark}[Sensitivity to the affine coordinate and higher $p$-adic digits]
\label{rem:coord-sensitivity}
Theorem~\ref{thm:fourth-order-equiv} relies genuinely on the fixed graph coordinate $u = X - y$ and the determinant-one recipe $d = t - 1$:
\begin{enumerate}
  \item A nonlinear coordinate substitution $u \mapsto u + h u^3$ preserves the ideal $(u^4)$ and the tangent at $u=0$ while shifting $t \mapsto t + h$. Likewise, discarding the constant generators $b \colon V \to M$ (retaining only the conjugacy class of $T = X|_M$) loses the varying parameter $t$ completely.
  \item Over $\Z_p$ ($p \ge 5, p \ne 23$), comparing $t = 3$ and $t' = 3 + p^r$ ($r \ge 1$) gives modifications agreeing identically modulo $p^r$ whose associated ordered curves differ at order $p^{r+1}$ by the equivalence of Theorem~\ref{thm:fourth-order-equiv}(2).
  \item A shorter cyclic modification (order $\le 3$) kills the quadratic term via $\lambda = -c$ and leaves no cubic invariant $t$.
\end{enumerate}
\end{remark}

\subsection{Higher-order cyclic thickenings and literal coordinate scaling}

We now show how cyclic modifications of order $m \ge 4$ (with an arbitrary scalar multiplicity factor $u^e$, $e \ge 0$) produce a thickened ordered elliptic scheme over $H[v]/(v^{m-3})$ via the classical Schwarzian derivative, and we contrast this with literal scaling of the graph coordinate.

\begin{theorem}[Higher-order Schwarzian thickening and characteristic-$5$ breakdown]
\label{thm:higher-order-thickening}
Fix integers $m \ge 4$ and $e \ge 0$, and consider a decrease $u^e L \subset V[X]$ where $L = \ker(V[X] \twoheadrightarrow M)$ has quotient $M$ invertible over $H[u]/(u^m)$, generated by $V$, with invertible tangent at $u=0$ and cubic invariant $t, t-1 \in H^\times$.
\begin{enumerate}
  \item Removing $u^e$ by the colon ideal $(u^e L : u^e) = L$ and substituting $u = v + w$ modulo $(v^{m-3}, w^4)$ canonically produces an oriented cyclic fourth-order modification—hence an ordered elliptic scheme $E_{P,v}$—over the nilpotent thickening $H[v]/(v^{m-3})$. In the normalized frame at $u=0$ where $L$ has slope $f(u) = u + \sum_{j=3}^{m-1} a_j u^j$, its cross-ratio parameter is one-sixth of the Schwarzian derivative:
  \begin{equation}
    \label{eq:schwarzian-Tv}
    T(v) \;=\; \frac{f'''(v)}{6 f'(v)} - \left(\frac{f''(v)}{2 f'(v)}\right)^2 \;=\; \frac{1}{6}\, S(f)(v) \;\in\; H[v]/(v^{m-3}).
  \end{equation}
  \item The coefficient of $v^{j-3}$ in $T(v)$ is $\binom{j}{3} a_j$ plus a polynomial in $a_3, \dots, a_{j-1}$. Consequently, $(T(v), P)$ recovers the full normalized order-$m$ jet uniquely whenever $(m-1)!$ is invertible in $H$.
  \item This recovery fails in residue characteristic $5$: for $m = 6$, $\binom{5}{3} = 10$ vanishes modulo $5$, so the $a_5 u^5$ term disappears completely over $\F_5$ and is not arbitrarily attainable over $\Z_5$.
\end{enumerate}
\end{theorem}

\begin{proof}
Every monomial $v^a w^b$ of total degree $a + b = m$ satisfies either $a \ge m - 3$ or $b \ge 4$, because $(m-4) + 3 = m - 1 < m$. Thus $(v+w)^m = 0$ identically in $H[v,w]/(v^{m-3}, w^4)$, so substituting $u = v + w$ into $L$ defines a well-defined cyclic fourth-order modification in $w$ over the base ring $H[v]/(v^{m-3})$.

In the normalized frame $(a, b_1)$ at $u=0$, write $L = \langle a + f(u) b_1 \rangle$ with $f(u) = u + \sum_{j=3}^{m-1} a_j u^j$. Expanding around $v$ gives
\[
  f(v + w) \;=\; f(v) + f'(v) w + \frac{f''(v)}{2} w^2 + \frac{f'''(v)}{6} w^3 \;\pmod{w^4}.
\]
In the shifted projective coordinates $(a + f(v) b_1,\, f'(v) b_1)$, the slope in $w$ is $w + \frac{f''(v)}{2f'(v)} w^2 + \frac{f'''(v)}{6f'(v)} w^3 \pmod{w^4}$. Applying~\eqref{eq:t-invariant} yields~\eqref{eq:schwarzian-Tv} directly. Since $H[v]/(v^{m-3}) \twoheadrightarrow H$ is a nilpotent thickening, the $\mu_2$-torsor $P$ lifts uniquely up to unique isomorphism by topological invariance of finite \'etale schemes, proving~(1).

Expanding $f'(v) = 1 + O(v^2)$, $f''(v) = \sum_{j=3}^{m-1} j(j-1) a_j v^{j-2}$, and $f'''(v) = \sum_{j=3}^{m-1} j(j-1)(j-2) a_j v^{j-3}$, the term $(f''(v)/(2f'(v)))^2$ depends only on $a_3, \dots, a_{j-2}$ in degree $v^{j-3}$, while $\frac{f'''(v)}{6 f'(v)}$ contributes $\frac{j(j-1)(j-2)}{6} a_j = \binom{j}{3} a_j$ plus lower-index terms. For $m=6$,
\[
  T(v) \;=\; a_3 + 4 a_4 v + (10 a_5 - 12 a_3^2) v^2 \;\pmod{v^3}.
\]
When $(m-1)! \in H^\times$, every $\binom{j}{3}$ ($3 \le j \le m-1$) is a unit and recursion recovers $a_3, \dots, a_{m-1}$ uniquely. When $m=6$, $\binom{5}{3} = 10 \equiv 0 \pmod 5$, proving~(2) and~(3).
\end{proof}

\begin{figure}[htbp]
  \centering
  \setlength{\unitlength}{1bp}%
  \begin{picture}(420,186)(0,0)
    \put(0,0){\includegraphics{figures/fig_schwarzian_to_curve.pdf}}
    \put(210,171){\makebox(0,0){\scriptsize\textsc{Truncated Schwarzian Normalization and Signed Elliptic Equivalence (Theorem~\ref{thm:fourth-order-equiv})}}}
    \put(69,147){\makebox(0,0){\scriptsize\textbf{Cyclic 4th-Order Jet}}}
    \put(69,132){\makebox(0,0){\scriptsize $L(u) = \langle a + f(u) b_0 \rangle$}}
    \put(69,117){\makebox(0,0){\scriptsize $f(u) = u + c u^2 + d u^3$}}
    \put(140,144){\makebox(0,0){\scriptsize $\lambda=-c$}}
    \put(210,147){\makebox(0,0){\scriptsize\textbf{Normalized Pair $(t,P)$}}}
    \put(210,132){\makebox(0,0){\scriptsize $\langle a + (u + t u^3) b_1 \rangle$}}
    \put(210,117){\makebox(0,0){\scriptsize $t = d - c^2$, $\mu_2$-torsor $P$}}
    \put(280,144){\makebox(0,0){\scriptsize $\sim$}}
    \put(351,147){\makebox(0,0){\scriptsize\textbf{Signed Curve $E_P$}}}
    \put(351,132){\makebox(0,0){\scriptsize $z^2 = (t-1)w(w-1)(w-t)$}}
    \put(351,117){\makebox(0,0){\scriptsize ordered $E_P[2]$, odd quotients}}
    \put(103,70){\makebox(0,0){\scriptsize\textbf{Higher Order $m \ge 4$ (Theorem~\ref{thm:higher-order-thickening})}}}
    \put(103,48){\makebox(0,0){\scriptsize Thickening $H[v]/(v^{m-3})$ via $u=v+w$}}
    \put(103,33){\makebox(0,0){\scriptsize $T(v) = \frac{1}{6}S(f)(v) = \sum \binom{j}{3} a_j v^{j-3} + \cdots$}}
    \put(103,18){\makebox(0,0){\scriptsize Invertible if $(m-1)!\in H^\times$; fails at $p=5, m=6$}}
    \put(317,70){\makebox(0,0){\scriptsize\textbf{Why Literal Scaling Fails (Remark~\ref{rem:literal-scaling})}}}
    \put(317,48){\makebox(0,0){\scriptsize $v(u) \mapsto v(pu)$ stable $\iff$ split Rees lattice}}
    \put(317,33){\makebox(0,0){\scriptsize On 4th-order jet: $pu + t p^3 u^3$ loses tangent}}
    \put(317,18){\makebox(0,0){\scriptsize Rational match forces $\sigma t = p^2 t$ (impossible)}}
  \end{picture}
  \caption{Functorial passage from an oriented cyclic fourth-order modification to the signed elliptic moduli $(E_P, E_P[2])$, together with its higher-order Schwarzian extension and contrast against literal graph-coordinate scaling.}
  \label{fig:schwarzian-to-curve}
\end{figure}

\begin{remark}[Why literal coordinate scaling characterizes Rees lattices and breaks fourth-order jets]
\label{rem:literal-scaling}
Over a $\Z$-torsion-free base $A$, a bounded polynomial modification $u^m V[u] \subset L \subset V[u]$ with finite projective quotient $V[u]/L$ is stable under literal coordinate scaling $v(u) \mapsto v(p u)$ (for any integer $p > 1$) \emph{if and only if} $L$ is the Rees lattice of an integral direct-summand filtration on $V$: indeed, the Vandermonde matrix on $1, p, \dots, p^{m-1}$ puts a nonzero integer multiple of each homogeneous component of $v(u)$ into $L \bmod u^m$, and $\Z$-torsion-freeness of $V[u]/L$ forces each homogeneous component itself to lie in $L$. On a normalized fourth-order cyclic jet $\langle a + (u + t u^3) b_1 \rangle$, literal substitution $u \mapsto pu$ sends the slope to $p u + t p^3 u^3$, which destroys the invertible tangent integrally modulo $p$. Even after inverting $p$, dividing the slope by $p$ rescales the normalized cubic invariant to $p^2 t$, so matching the advanced jet would force $\sigma(t) = p^2 t$, which is impossible on any $p$-torsion-free supply with nonempty $p$-fibre and unit $t$. Thus Frobenius transport in \S\S\ref{sec:completed-transport}--\ref{sec:residue-prime} acts on torsion and cohomology via scalar extension along $\sigma$, never by literal coordinate rescaling.
\end{remark}

\section{Completed Prime-to-$p$ Transport and Generic Nonisogeny}
\label{sec:completed-transport}

\secguide{Over $p$-adically complete supplies ($p \ge 5, p \ne 23$), we lift relative Frobenius uniquely to commuting finite-flat torsion comparisons at every level prime to $p$, show that this comparison bridges geometrically nonisogenous characteristic-zero curves, and prove that the enhanced jet stack carries extra finite covers beyond the base position topos.}

\subsection{Henselian lifting of prime-to-$p$ torsion comparisons}

Fix a retained prime $p \ge 5$, $p \ne 23$, and work over $p$-adically complete $I$-marked supplies $(H,\sigma,L)$ over $R = \Z[1/138]$ (or pass to $p$-adic completions $\widehat H_p = W(H/p)$). Equip each slot $i \in I$ with an independent oriented rank-two plane $V_i$ and cyclic fourth-order modification $L_i$ on $u_i = X - y_i$ satisfying $t_i, t_i - 1 \in H^\times$, with associated signed elliptic scheme $E_i \to \Spec H$ via Theorem~\ref{thm:fourth-order-equiv}.

To advance slot $i$ alone, replace $(V_i, L_i)$ by its scalar extension $(\sigma^* V_i, \sigma^* L_i)$ over the same completed ring $H$, leaving all spectator slots $j \ne i$ unchanged.

\begin{theorem}[Completed prime-to-$p$ Frobenius transport]
\label{thm:completed-transport}
On $p$-adically complete supplies ($p \ge 5, p \ne 23$), for every slot $i \in I$ and every positive integer $N$ prime to $p$, there is a unique isomorphism of finite \'etale group schemes over $H$,
\[
  \Phi_{i,N} \colon E_i[N] \;\xrightarrow{\;\sim\;}\; (\sigma^* E_i)[N],
\]
reducing modulo $pH$ to the relative Frobenius isomorphism $F_{E_{i,0}/H_0} \colon E_{i,0}[N] \xrightarrow{\sim} E_{i,0}^{(p)}[N]$ ($H_0 = H/pH$). Moreover:
\begin{enumerate}
  \item The maps $\Phi_{i,N}$ commute across distinct slots $i \ne j$, are compatible with all inclusions and multiplications in $N$, multiply the Weil pairing by $p$ (i.e.\ raise $\mu_N$ to the $p$-th power), commute with odd quotient correspondences (Theorem~\ref{thm:fourth-order-equiv}(3)), and agree with tensor products under block advance on repeated records.
  \item On any higher-order thickening $H[v]/(v^{m-3})$ of Theorem~\ref{thm:higher-order-thickening}, $\Phi_{i,N}$ lifts uniquely from $v = 0$.
  \item If a $k$-fold return record is identified with the initial record via data pulled back from a finite-field model over $\F_q$ ($q = p^k$) with the standard identification, then the composite endomorphism $\pi$ on $E_i[N]$ satisfies the characteristic relation $\pi^2 - (q + 1 - \#E_i(\F_q))\pi + [q] = 0$. (Negating the return identification via central $[-1]$ negates the trace.)
\end{enumerate}
\end{theorem}

\begin{proof}
Because the equivalence of Theorem~\ref{thm:fourth-order-equiv} commutes with arbitrary base change, the signed elliptic scheme of the $i$-advanced record is $\sigma^* E_i$. Modulo $pH$, $\sigma$ reduces to the $p$-th power map on $H_0 = H/pH$, so $(\sigma^* E_i)_0 = E_{i,0}^{(p)}$. On $N$-torsion with $p \nmid N$, relative Frobenius $F_{E_{i,0}/H_0} \colon E_{i,0}[N] \to E_{i,0}^{(p)}[N]$ is an isomorphism because Verschiebung $V_{E_{i,0}/H_0}$ composes with it on both sides to $[p]$, which is invertible on $N$-torsion.

Since $H$ is $p$-adically complete, $(H, pH)$ is a henselian pair, and since $p \nmid N$, both $E_i[N]$ and $(\sigma^* E_i)[N]$ are finite \'etale over $\Spec H$. By the equivalence of finite \'etale categories over a henselian pair~\cite[Tag~09ZL]{StacksProject}, $F_{E_{i,0}/H_0}$ lifts uniquely to an $H$-scheme isomorphism $\Phi_{i,N} \colon E_i[N] \xrightarrow{\sim} (\sigma^* E_i)[N]$. By uniqueness of lifts on products $E_i[N] \times_H E_i[N]$, $\Phi_{i,N}$ is a group-scheme isomorphism, respects all transition maps in $N$, transforms the Weil pairing by the $p$-th power (matching $\deg(F) = p$ modulo $p$), and commutes with odd quotient correspondences by naturality of relative Frobenius modulo $p$. Its inverse is the unique lift of $p^{-1} V_{E_{i,0}/H_0}$.

Distinct slots act on independent factors, so the resulting squares commute and multiply to the simultaneous advance; on repeated records, block advance acts by the external product of the lifts. Over $H[v]/(v^{m-3})$, the pair $(H[v]/(v^{m-3}), (p, v))$ is henselian, giving~(2) by the same lifting equivalence. For~(3), over $\F_q$ ($q = p^k$), the geometric Frobenius $\pi$ satisfies $\pi^\vee \pi = [q]$ and $\deg(1 - \pi) = \# E_i(\F_q)$ by separability of $1 - \pi$, whence $\pi + \pi^\vee = q + 1 - \# E_i(\F_q)$; this identity pulls back to $H_0$ and lifts uniquely to $E_i[N]$ over $H$. Notice that a return of the position $y_i$ alone does not identify a moving jet; the polynomial relation requires the full reduced return to come from the finite-field model with the specified identification.
\end{proof}

\subsection{Generic nonisogeny and extra covers of the enhanced jet stack}
\label{subsec:enhanced-covers}

Theorem~\ref{thm:completed-transport} raises two natural questions: does the completed comparison descend to a characteristic-zero isogeny between $E_t$ and $E_{\sigma t}$, and do the finite \'etale covers of the enhanced fourth-order jet stack still reduce to $\Fin_{\mathrm{cont}}(\Pi^I)$? Both answers are sharply negative.

\begin{proposition}[Generic characteristic-zero nonisogeny and extra covers]
\label{prop:nonisogeny-and-covers}
\leavevmode
\begin{enumerate}
  \item \emph{Geometrically nonisogenous curves.} Let $p \ge 5, p \ne 23$, let $S = \F_p(x)^{\perf}$, and take the completed Witt supply $H = W(S)$ with Witt Frobenius $\sigma$, mark $y = p$, trivial sign torsor, and cubic invariant $t = [x]$. Then $\sigma(t) = [x^p] = t^p$, and the curves $E_t$ and $E_{t^p}$ compared at all prime-to-$p$ levels by Theorem~\ref{thm:completed-transport} are \emph{not} geometrically isogenous over $\overline{\Frac(H)}$.
  \item \emph{Simultaneous multi-prime completed supplies.} For any finite set $P$ of retained primes $p \ge 5$, taking $H = \prod_{p\in P} W(S_p)$ where $S_p$ is the $h$-adic completion of $\F_p(x)^{\perf}[h^{1/p^\infty}]$, with marks $y_p = (p + [h], 1, \dots, 1)$ and $t = [x]$ componentwise, produces primitive regular nonunits with independently moving $j$-invariants ($j(x^p) \ne j(x)$) and commuting prime-to-$P$ torsion comparisons.
  \item \emph{Failure of essential surjectivity on the enhanced stack.} While the original position observation rows retain $\FLC(\mathbf Y_I^{\mathrm{sm}}) \simeq \Fin_{\mathrm{cont}}(\Pi^I)$~\cite[Thm.~3.5]{DuchetAnnez2026Witness}, pullback from the position base is \emph{not} essentially surjective onto finite \'etale covers of the enhanced fourth-order jet stack: both the $\mu_2$-torsor $P$ and odd torsion $E_P[N]$ ($N > 1$ invertible) define finite \'etale covers not pulled back from the positions.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), $t = [x] \in W(\F_p(x)^{\perf})$ is transcendental over $\Q$: if a primitive polynomial $F(T) \in \Z[T]$ satisfied $F([x]) = 0$, reducing modulo $p$ would give $\bar F(x) = 0$ in $\F_p(x)^{\perf}$, impossible since $\bar F \ne 0$. Any geometric isogeny between $E_t$ and $E_{t^p}$ over $\overline{\Frac(H)}$ is determined by a finite kernel subgroup and an equality of $j$-invariants, hence would already be defined over $\overline{\Q(t)}$. Consider the $j$-invariant of $E_t$:
\begin{equation}
  \label{eq:legendre-j}
  j(t) \;=\; \frac{256 (1 - t + t^2)^3}{t^2 (1 - t)^2}.
\end{equation}
Let $\zeta_p \in \Qb$ be a primitive $p$-th root of unity. At the valuation $t = \zeta_p$ of $\Qb(t)$, we have $\zeta_p \notin \{0, 1\}$, so $E_t$ has good reduction and trivial geometric inertia on its $\ell$-adic Tate module ($\ell \ne p$). On the other hand, at $t = \zeta_p$ we have $t^p = 1$, where $j(t^p)$ has a pole of order $2$. After a finite extension of $\Qb((t - \zeta_p))$, $E_{t^p}$ acquires split multiplicative reduction (by Tate uniformization) with nonzero unipotent inertia shear, which cannot be killed by any finite base change. Hence $E_t$ and $E_{t^p}$ cannot be isogenous over $\overline{\Q(t)}$. (This does not contradict Theorem~\ref{thm:completed-transport}, whose comparison lives over the $p$-adically complete ring $W(S)$ and does not descend to $\Q(t)$.)

For~(2), each $S_p$ is a perfect domain (by series expansion with finitely many exponents below any bound); in the $p$-th factor, $p + [h]$ is regular with unit first Witt correction at $h = 0$, while in every other factor the mark is $1$. Gluing componentwise comparisons along clopen factors gives commuting torsion isomorphisms at every level prime to $P$ (noting that projection to a subproduct can turn a listed nonunit into a unit, so restricts coefficients rather than supply arrows).

For~(3), the residual sign torsor $P$ is a finite \'etale $\mu_2$-cover of the enhanced fourth-order jet stack on which the central automorphism $-I \in \SL(V)$ acts nontrivially, whereas $-I$ acts trivially on every cover pulled back from the underlying position topos. Odd torsion $E_P[N]$ ($N \ge 3$ invertible) likewise exhibits nontrivial geometric monodromy over the parameter $t$, precluding pullback from the positions.
\end{proof}

\section{Connected Multi-Prime Transport, Maximal Constant Torsion, and the Level-Eight Obstruction}
\label{sec:connected-transport}

\secguide{To bridge distinct primes over a single connected domain (rather than a product of $p$-adic completions), we introduce the branch-decorated conic $3r^2 - 2s^2 = 1$ (a $\Q$-form of $Y(4)$). We compute its maximal constant geometric torsion $E[\gcd(4,N)]$, construct commuting place-indexed level-$4$ arrows, and separate the Weil-determinant congruence from the strictly stronger level-$8$ geometric inertia obstruction.}

\subsection{The $Y(4)$-twist conic and maximal constant geometric torsion}

Fix a nonempty finite set $P$ of retained primes $p \ge 5$ ($p \ne 23$) and localize the base ring to $R_P = \Z_{(P)}$ (inverting all integers prime to $\prod_{p\in P} p$, in particular $2$, $3$, and $23$). Consider the smooth affine conic over $R_P$ given by
\begin{equation}
  \label{eq:y4-conic}
  C^\circ \colon\; 3 r^2 - 2 s^2 \;=\; 1, \qquad r, s \;\text{ units},
\end{equation}
mapping to $Y(2) = \PP^1_t \setminus \{0, 1, \infty\}$ via the branch decoration
\begin{equation}
  \label{eq:branch-dec}
  t \;=\; 3 r^2, \qquad 1 - t \;=\; -2 s^2 \qquad (\text{so } d \;=\; t - 1 \;=\; 2 s^2).
\end{equation}
Note that $C^\circ$ is a geometrically integral rational curve with $R_P$-point $(r,s) = (1,1)$ (corresponding to $t = 3$). Its smooth projective completion $C \cong \PP^1$ over $\Q$ maps to $\PP^1_t$ as a degree-$4$ Galois $(\Z/2)^2$-cover branched of index $2$ over each of the three cusps $t = 0$ ($r = 0$, two points $s = \pm 1/\sqrt{-2}$), $t = 1$ ($s = 0$, two points $r = \pm 1/\sqrt{3}$), and $t = \infty$ (two points $r/s = \pm\sqrt{2/3}$). Thus $C^\circ$ (having genus $0$ and $6$ cusps) is classically a \textbf{$\Q$-form of the modular curve $Y(4)$}.

Now let $T$ be any connected $R_P$-domain carrying an $I$-tuple of independently varying fourth-order modifications whose cubic invariants satisfy~\eqref{eq:branch-dec} for units $r_{i,j}, s_{i,j} \in T^\times$ with trivializable frame torsor $P$, such that the fraction field $K = \Frac(T)$ is a purely transcendental extension of $\Q(C^\circ)$ (in particular, $K$ is regular over $\Q$). Two explicit classes of such connected domains are constructed below: a $\delta$-supply in Proposition~\ref{prop:connected-supply} and the full-untilt Laurent overlap ring in Theorem~\ref{thm:laurent-overlap}. Let $K_c = K \Qb$ be the extension obtained by adjoining all algebraic constants, and let $E = E_t \colon z^2 = (t-1)w(w-1)(w-t)$ be the split signed elliptic curve over $T$.

\begin{theorem}[Maximal constant torsion on the varying $Y(4)$-twist family]
\label{thm:max-constant-torsion}
For every positive integer $N$ invertible in $R_P$, the subgroup of $K_c$-rational $N$-torsion points of $E$ is exactly
\begin{equation}
  \label{eq:max-torsion}
  A_N \;=\; E[N](K_c) \;=\; E[\gcd(4, N)](K_c).
\end{equation}
Moreover, $A_N$ descends to a finite \'etale group scheme over $R_P$ whose pullback to $T$ equals the full $\gcd(4,N)$-torsion subgroup scheme $E[\gcd(4,N)] \subset E$.
\end{theorem}

\begin{proof}
Set $d = t - 1 = 2s^2$ and change coordinates on $E_t$ to $x = d w$, $Y = d z$, giving the monic Weierstrass equation
\[
  Y^2 \;=\; x(x - d)(x - d t),
\]
with three roots $e_1 = 0$, $e_2 = d = 2s^2$, and $e_3 = dt = 6 r^2 s^2$. Their pairwise differences are
\[
  e_2 - e_1 \;=\; 2 s^2, \qquad e_3 - e_1 \;=\; 6 r^2 s^2, \qquad e_3 - e_2 \;=\; d(t - 1) \;=\; d^2 \;=\; 4 s^4.
\]
Thus over the finite \'etale constant extension $R'_P = R_P[i, \sqrt{2}, \sqrt{3}]$ (unramified over $R_P$ since $6 \in R_P^\times$), every directed difference $e_\alpha - e_\beta$ ($\alpha \ne \beta$) is a square of an explicit unit in $T \otimes_{R_P} R'_P$. By the classical $4$-torsion halving formula (cf.\ Yelton~\cite[\S 2]{Yelton2018}): for any root $e$ and square roots $A^2 = e - e'$, $B^2 = e - e''$ of its differences from the other two roots, the four points
\begin{equation}
  \label{eq:4-torsion-formula}
  \bigl(e + AB,\; AB(A + B)\bigr) \qquad (\text{independent signs of } A, B)
\end{equation}
lie on the cubic (since $(e + AB - e)(e + AB - e + A^2)(e + AB - e + B^2) = AB(A+B)^2 AB$) and have tangent line $Y = (A+B)(X - e)$ passing through $(e, 0)$ (since $(X-e)(X-e+A^2)(X-e+B^2) - (A+B)^2(X-e)^2 = (X-e)(X-e-AB)^2$), hence are the four halves of $(e,0)$. Because $A$, $B$, and $A \pm B$ are units everywhere on $C^\circ$, these $12$ points together with $E[2]$ exhaust all $16$ points of $E[4]$ over $T \otimes_{R_P} R'_P$. Because $K$ is regular over $\Q$, $T \otimes_{R_P} R'_P$ is a domain; the addition table of these $16$ global sections is constant, and evaluation defines an isomorphism from a constant group over $R'_P$ to $E[4]_{T \otimes R'_P}$ that is equivariant for $\Gal(R'_P/R_P)$ (and invariant under frame negation and root relabelling), hence descends to a finite \'etale group over $R_P$. This proves $E[\gcd(4,N)] \subseteq A_N$.

For the reverse inclusion (maximality), extend constants to $\C$. The extra variables in $K/\Q(C^\circ)$ are purely transcendental and contribute no new algebraic torsion points. Over $\C(C^\circ)$, the twist factor $t - 1 = 2s^2$ is a square, so $E$ is isomorphic to the untwisted Legendre curve $y^2 = w(w-1)(w-t)$ pulled back along the $(\Z/2)^2$-cover $C^\circ_\C \to \PP^1_t \setminus \{0,1,\infty\}$. Over the base $Y(2)_\C$, fix a basepoint $0 < t < 1$; the lifts of the real intervals $[0,t]$ and $[t,1]$ in the double cover meet transversely once at $w = t$ (in the local square-root coordinate at the branch point) and form a symplectic basis of $H_1(E_t(\C), \Z)$. As $t$ loops around $0$ or $1$, the standard Picard--Lefschetz Dehn-twist calculation gives monodromy generators $\gamma_0 = \left(\begin{smallmatrix} 1 & 2 \\ 0 & 1 \end{smallmatrix}\right)$ and $\gamma_1 = \left(\begin{smallmatrix} 1 & 0 \\ -2 & 1 \end{smallmatrix}\right)$ (since the smoothing parameter at the node has order $2$ in the Legendre family; equivalently, the monodromy of $Y(2)$ is $\Gamma(2)$).

Because $C^\circ_\C \to Y(2)_\C$ has ramification index $2$ at both $t = 0$ and $t = 1$, the squared loops lift to closed loops on $C^\circ_\C$ with monodromy matrices
\begin{equation}
  \label{eq:monodromy-shears}
  \gamma_0^2 \;=\; \begin{pmatrix} 1 & 4 \\ 0 & 1 \end{pmatrix}, \qquad
  \gamma_1^2 \;=\; \begin{pmatrix} 1 & 0 \\ -4 & 1 \end{pmatrix} \;\in\; \Gamma(4).
\end{equation}
Any $N$-torsion point rational over $\C(C^\circ)$ extends across the smooth open $C^\circ_\C$ by normality and finiteness, hence defines a vector $v = (a, b)^t \in (\Z/N\Z)^2$ fixed by both $\gamma_0^2$ and $\gamma_1^2$. The equations $(\gamma_0^2 - I)v = (4b, 0)^t = 0$ and $(\gamma_1^2 - I)v = (0, -4a)^t = 0$ in $(\Z/N\Z)^2$ force $4a \equiv 4b \equiv 0 \pmod N$, i.e.\ $v \in E[\gcd(4,N)]$.
\end{proof}

\subsection{Connected multi-prime $\delta$-supplies and place-indexed level-$4$ arrows}

We first verify that connected multi-prime $\delta$-supplies carrying independently varying copies of $C^\circ$ actually exist over $R_P$.

\begin{proposition}[Existence of connected varying $Y(4)$-twist $\delta$-supplies]
\label{prop:connected-supply}
Let $P$ be any nonempty finite set of retained primes $p \ge 5$ ($p \ne 23$), and let $I$ be a finite nonempty index set. There exists a connected $\Z$-torsion-free domain $H_P$ over $R_P = \Z_{(P)}$ with commuting slot automorphisms $\sigma_i$ (multiplying to total shift $\sigma$ lifting $p$-th powers modulo every $p \in P$), bilateral orbits of primitive regular nonunits $y_{i,j} \in H_P$, and independent varying conic coordinates $(r_{i,j}, s_{i,j}) \in C^\circ(H_P)$ ($i \in I, j \in \Z$) whose successive $j$-invariants are algebraically independent over $\Q$, and whose fraction field $\Frac(H_P)$ is regular over $\Q$.
\end{proposition}

\begin{proof}
Over $\Q$, form the tensor product $A_\Q$ of the coordinate rings of independent copies of the open conic $C^\circ \colon 3r_{i,j}^2 - 2s_{i,j}^2 = 1$ ($r_{i,j} s_{i,j} \ne 0$) and independent polynomial variables $y_{i,j}$ for all $i \in I$, $j \in \Z$. Because finite products of geometrically integral varieties are geometrically integral, $A_\Q$ is a domain whose fraction field is regular over $\Q$. Let $\sigma_i$ increment $j \mapsto j+1$ in slot $i$ alone and fix all slots $i' \ne i$; let $\sigma = \prod_{i\in I} \sigma_i$ be the simultaneous shift.

Inside the localization of $A_\Q$ at all $r_{i,j}, s_{i,j}$ and all elements
\[
  u_{p,i,j} \;=\; p + \frac{\sigma(y_{i,j}) - y_{i,j}^p}{p} \qquad (p \in P,\; i \in I,\; j \in \Z),
\]
let $H_P$ be the smallest $R_P$-subalgebra containing all coordinates $r_{i,j}^{\pm 1}, s_{i,j}^{\pm 1}, y_{i,j}$, all $u_{p,i,j}^{-1}$, and closed under $\sigma_i^{\pm 1}$ and all operations $\delta_p(x) = (\sigma(x) - x^p)/p$ ($p \in P$) (obtained as the union over finite iterations of $\delta_p$). By construction $H_P$ is a domain with $\Frac(H_P) = \Frac(A_\Q)$, stable under commuting $\sigma_i^{\pm 1}$, and $\sigma$ lifts $p$-th powers modulo every $p \in P$.

To verify that every $y_{i,j}$ is a nonunit with nonempty $p$-fibres for every $p \in P$, evaluate $H_P \to \Z_p$ (with identity shift) by sending every $y_{i,j} \mapsto p$ and every $(r_{i,j}, s_{i,j}) \mapsto (1,1)$. Under this evaluation, for the active prime $p$, $u_{p,i,j} \mapsto p + (p - p^p)/p = p + 1 - p^{p-1} \equiv 1 \pmod p$ (a unit in $\Z_p$), while for $q \in P \setminus \{p\}$, $u_{q,i,j} \mapsto q + (p - p^q)/q \equiv q \pmod p$ (also a unit in $\Z_p$!). Because every $\delta_q$ preserves $\Z_p$ with identity shift, the evaluation extends inductively to all of $H_P$. Similarly, for any perfect complete local $\F_p$-algebra $S$ and $h_i \in \mathfrak m_S$, evaluating $y_{i,0} \mapsto p + [h_i]$ in $W(S)$ extends to $H_P \to W(S)$. Finally, $(p, y_{i,j}, \delta_p y_{i,j}) = H_P$ because $p + \delta_p y_{i,j} = u_{p,i,j} \in H_P^\times$.
\end{proof}

Now let $T$ be either the connected $\delta$-supply $H_P$ of Proposition~\ref{prop:connected-supply} or the connected Laurent overlap domain of Theorem~\ref{thm:laurent-overlap} below. Let $\Gamma = \Gal(\Q(i, \sqrt{2}, \sqrt{3})/\Q) \cong (\Z/2\Z)^3$. For each prime $q \in P$ ($q \ge 5$), define its \emph{Frobenius tag} $\gamma_q \in \Gamma$ by the quadratic residue symbols:
\begin{equation}
  \label{eq:frobenius-tag}
  \gamma_q \colon \bigl(i,\, \sqrt{2},\, \sqrt{3}\bigr) \;\longmapsto\;
  \left(\Bigl(\frac{-1}{q}\Bigr) i,\; \Bigl(\frac{2}{q}\Bigr) \sqrt{2},\; \Bigl(\frac{3}{q}\Bigr) \sqrt{3}\right).
\end{equation}
Note that $\gamma_q$ depends only on $q \bmod 24$; for example, $5 \equiv 29 \equiv 5 \pmod{24}$ share the identical tag $\gamma_5 = \gamma_{29} = (+1, -1, -1)$, whereas $7 \equiv 7 \pmod{24}$ has tag $\gamma_7 = (-1, +1, -1)$.

On a slot $i$, write $E_{i,j}$ for the $j$-th translate of the signed curve $E_i$ (using a trivializable frame torsor with shift-invariant sign changes), and write $D_{i,j} \colon A_4(E_{i,j}) \xrightarrow{\sim} A_4(E_{i,j+1})$ for the section transport induced by the slot shift $\tau_i$ fixing $\Qb$.

\begin{theorem}[Place-indexed horizontal level-$4$ transport]
\label{thm:level4-transport}
For every slot $i \in I$, integer $j \in \Z$, and prime $q \in P$, the composite $D_{i,j} \circ \gamma_q$ descends via Theorem~\ref{thm:max-constant-torsion} to a canonical group-scheme isomorphism over the connected domain $T$,
\[
  \Psi_{i,j,q} \colon E_{i,j}[4] \;\xrightarrow{\;\sim\;}\; E_{i,j+1}[4],
\]
fixing all spectator slots $i' \ne i$ by the identity, with the following properties:
\begin{enumerate}
  \item \emph{Inter-prime multiplication and commutativity.} On the common fibre $A_4$, successive arrows satisfy $D_{i,j+1}\gamma_{q'} \circ D_{i,j}\gamma_q = D_{i,j+1} D_{i,j} (\gamma_{q'} \gamma_q)$, arrows on distinct slots commute, and every $\Psi_{i,j,q}$ respects the level-$2$ inclusion and multiplication by $2$.
  \item \emph{Mod-$q$ Frobenius specialization (active vs.\ foreign slots).} Modulo $q$:
  \begin{itemize}
    \item on any active $q$-slot (where $\tau_i$ reduces to the $q$-th power map on the coordinates $(r_{i,j}, s_{i,j}) \bmod q$), $\Psi_{i,j,q} \bmod q$ coincides with the relative Frobenius isomorphism $F_{E_{i,j}/(T/q)} \colon E_{i,j}[4]_{\bmod q} \xrightarrow{\sim} E_{i,j}^{(q)}[4]_{\bmod q}$, and therefore agrees with the Henselian lift of Theorem~\ref{thm:completed-transport} over $\widehat T_q$;
    \item on a foreign slot of the Laurent domain $T$ of \S\ref{sec:overlaps-peeling} (where $(r_{i,j}, s_{i,j})$ evaluates to the constant $\F_q$-point $(1,1)$ at every $j$, giving $t=3$ over $\F_q$ while $\tau_i$ acts as the identity on $B_q$), $\Psi_{i,j,q} \bmod q$ still agrees with relative Frobenius on the constant $\F_q$-curve $E_3[4]$ in the translated frames (without claiming that $\tau_i$ induces Frobenius on $B_q$).
  \end{itemize}
  \item \emph{Single multi-prime horizontal comparison.} Whenever all primes in $P$ share the same residue class modulo $24$ (for instance $P = \{5, 29\}$ on $H_{\{5,29\}}$), the single unchanged horizontal isomorphism $\Psi_{i,j,5} = \Psi_{i,j,29} \colon E_{i,j}[4] \xrightarrow{\sim} E_{i,j+1}[4]$ over $T$ specializes simultaneously to the completed Frobenius comparisons of Theorem~\ref{thm:completed-transport} at every prime in $P$.
\end{enumerate}
\end{theorem}

\begin{proof}
Because $\Gamma = \Gal(\Q(i,\sqrt{2},\sqrt{3})/\Q)$ is abelian, every $\gamma_q \in \Gamma$ commutes with the Galois descent action on $A_4 = E_{i,j}[4](T \otimes_{R_P} R'_P)$, and $D_{i,j}$ commutes with $\Gamma$ by definition. Hence $D_{i,j}\gamma_q$ descends by finite \'etale descent along $T \to T \otimes_{R_P} R'_P$ to a group-scheme isomorphism $\Psi_{i,j,q} \colon E_{i,j}[4] \xrightarrow{\sim} E_{i,j+1}[4]$ over $T$ (even on disconnected pullbacks, provided frame sign changes are shift-invariant: a sign $g \in \mu_2$ with $\sigma(g) = -g$ on a swapped pair of rational factors would negate one side of the naturality square relative to the other, which is impossible on $4$-torsion). Changing $r$ or $s$ by a constant sign acts by a constant permutation commuting with $\Gamma$, and frame inversion $[-1]$ likewise commutes.

Part~(1) follows immediately from $D_{i,j} \gamma = \gamma D_{i,j}$ and independence of slots. For~(2), in the explicit $4$-torsion formula~\eqref{eq:4-torsion-formula}, every coordinate is a polynomial in $r_{i,j}, s_{i,j}$ and the constants $i, \sqrt{2}, \sqrt{3}$. Modulo $q$, $\gamma_q$ raises $i, \sqrt{2}, \sqrt{3}$ to their $q$-th powers by quadratic reciprocity~\eqref{eq:frobenius-tag}; on an active $q$-slot, $\tau_i$ raises $r_{i,j}, s_{i,j}$ to their $q$-th powers modulo $q$, and on a foreign slot evaluating to $(1,1)$, $1^q = 1$. Thus in both cases $\Psi_{i,j,q} \bmod q$ sends every $4$-torsion section to its $q$-th power, matching relative Frobenius $F_q$ on $E_{i,j}[4]_{\bmod q}$. By uniqueness of Henselian lifting (Theorem~\ref{thm:completed-transport}), $\Psi_{i,j,q}$ agrees over $\widehat T_q$ with the completed comparison $\Phi_{i,4}$. Part~(3) follows since $5 \equiv 29 \equiv 5 \pmod{24}$ implies $\gamma_5 = \gamma_{29}$.
\end{proof}

\subsection{Two global obstructions: Weil determinant vs.\ level-$8$ geometric inertia}
\label{subsec:level8-obstruction}

Theorem~\ref{thm:level4-transport} reaches level $4$ across primes on a connected domain. Why can it neither unify arbitrary primes (such as $5$ and $7$) into one unchanged map, nor extend to level $8$ even with place-indexed arrows? Two strictly distinct mechanisms govern these barriers.

\begin{theorem}[Weil-determinant obstruction and the stronger level-$8$ inertia ceiling]
\label{thm:level8-obstruction}
Let $T$ be a connected domain carrying independent translates of the conic family $C^\circ$ over $R_P$ (Proposition~\ref{prop:connected-supply} or Theorem~\ref{thm:laurent-overlap}), with $K = \Frac(T)$ and $K_c = K\Qb$.
\begin{enumerate}
  \item \emph{One-map Weil-determinant obstruction.} On any connected base with nonempty fibres at two distinct primes $p, \ell \in P$, a single unchanged isomorphism $E_t[N] \xrightarrow{\sim} E_{\sigma t}[N]$ (for $N$ invertible) specializing to relative Frobenius at both $p$ and $\ell$ forces
  \[
    p \;\equiv\; \ell \pmod N.
  \]
  In particular, no single unchanged level-$4$ map can serve both $p = 5$ and $\ell = 7$ (where $5 \equiv 1 \not\equiv 3 \equiv 7 \pmod 4$).
  \item \emph{Stronger geometric inertia obstruction at level $8$.} Even allowing distinct place-indexed arrows, there is \emph{no} isomorphism—and not even a projective isomorphism—between $E_{i,0}[8]_{K_c}$ and $E_{i,1}[8]_{K_c}$ over $K_c = K\Qb$. (On the undecorated generic parameter $t$, the same valuation at $t = 0$ has $j$-pole order $2$ and already obstructs horizontal level $4$.)
  \item \emph{Extra geometric cover.} Even on the framed decorated conic $C^\circ$, adjoining $\sqrt{r_{i,0}}$ defines a finite \'etale quadratic cover with nontrivial geometric monodromy around the cusp $r_{i,0} = 0$ while holding all position variables fixed, so finite covers of the enhanced conic family strictly exceed $\Fin_{\mathrm{cont}}(\Pi^I)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), any isomorphism of elliptic $N$-torsion schemes induces an automorphism of $\det(E[N]) \cong \mu_N$, which over a connected base is multiplication by a single locally constant element $u \in (\Z/N\Z)^\times$. Specializing to relative Frobenius at $p$ forces $u \equiv p \pmod N$, and specializing at $\ell$ forces $u \equiv \ell \pmod N$, hence $p \equiv \ell \pmod N$.

For~(2), work over $K_c = K\Qb$ and consider the discrete valuation $v$ of $K_c$ defined by the divisor $r_{i,0} = 0$ on the compactified conic in slot $i$ at translate $0$, holding all other translates $(r_{i,j}, s_{i,j})$ ($j \ne 0$) and all other slots generic. (Even though $r_{i,0} = 0$ is deleted from $C^\circ$, it defines a discrete valuation of the function field $K_c$.) At this valuation:
\begin{itemize}
  \item $t_{i,0} = 3 r_{i,0}^2$ has valuation $2$, and $d_{i,0} = t_{i,0} - 1 = 2 s_{i,0}^2$ is a square unit over the strict henselization of the valuation ring;
  \item by~\eqref{eq:legendre-j}, $j(t_{i,0}) = 256(1 - t_{i,0} + t_{i,0}^2)^3 / (t_{i,0}^2 (1 - t_{i,0})^2)$ has a pole of order $4$;
  \item hence $E_{i,0}$ has split multiplicative reduction with Tate period $Q$ of valuation $v(Q) = 4$ (by formal inversion of $1/j(Q) = Q - 744 Q^2 + \cdots$).
\end{itemize}
By the Kummer inertia formula for Tate curves~\cite[\S 8.7]{KatzMazur1985}, a generator of tame inertia at $v$ acts on $E_{i,0}[8]$ in a symplectic basis by the unipotent shear $\left(\begin{smallmatrix} 1 & 4 \\ 0 & 1 \end{smallmatrix}\right) \pmod 8$, which is \emph{nonscalar} (not in $\{\pm I, \pm 3 I\} \bmod 8$). Meanwhile, the advanced curve $E_{i,1}$ depends on $(r_{i,1}, s_{i,1})$, which are units at $v$, so $E_{i,1}$ has good reduction and trivial inertia on $E_{i,1}[8]$. Because nonscalar inertia cannot be removed by a scalar twist, no isomorphism—not even projective—can exist between $E_{i,0}[8]$ and $E_{i,1}[8]$ over $K_c$. (Equivalently, in~\eqref{eq:monodromy-shears}, $\gamma_0^2 \equiv \left(\begin{smallmatrix} 1 & 4 \\ 0 & 1 \end{smallmatrix}\right) \not\equiv I \pmod 8$ acts nontrivially on $E_{i,0}[8]$ while fixing $E_{i,1}[8]$; see also Yelton~\cite{Yelton2018} for the explicit radical generators of $8$-division fields.) On the undecorated parameter $t$, the valuation $t_{i,0} = 0$ gives $v(j) = -2$, $v(Q) = 2$, and nonscalar shear $2 \bmod 4$, already obstructing level $4$.

For~(3), $r_{i,0}$ has a simple zero at $r_{i,0} = 0$ on the compactified conic, so $C^\circ[\sqrt{r_{i,0}}]$ is ramified at $r_{i,0} = 0$ and has nontrivial geometric monodromy over the fixed position variables.
\end{proof}

\begin{figure}[htbp]
  \centering
  \setlength{\unitlength}{1bp}%
  \begin{picture}(420,212)(0,0)
    \put(0,0){\includegraphics{figures/fig_conic_monodromy.pdf}}
    \put(103,195){\makebox(0,0){\scriptsize\textbf{The $Y(4)$-Twist Conic \& Monodromy}}}
    \put(317,195){\makebox(0,0){\scriptsize\textbf{Level-$4$ Tags vs.\ Level-$8$ Ceiling}}}
    \put(103,170){\makebox(0,0){\scriptsize $C^\circ \colon 3r^2 - 2s^2 = 1,\; rs \ne 0$}}
    \put(103,152){\makebox(0,0){\scriptsize $\Q$-form of $Y(4)$ (genus $0$, $6$ cusps)}}
    \put(144,130){\makebox(0,0){\scriptsize $(\Z/2)^2$-cover}}
    \put(103,106){\makebox(0,0){\scriptsize $Y(2) = \PP^1_t \setminus \{0,1,\infty\}$}}
    \put(103,92){\makebox(0,0){\scriptsize $t = 3r^2,\; 1-t = -2s^2$}}
    \put(103,57){\makebox(0,0){\scriptsize Squared Picard--Lefschetz shears:}}
    \put(103,38){\makebox(0,0){\scriptsize $\gamma_0^2 = \left(\begin{smallmatrix} 1 & 4 \\ 0 & 1 \end{smallmatrix}\right),\quad \gamma_1^2 = \left(\begin{smallmatrix} 1 & 0 \\ -4 & 1 \end{smallmatrix}\right) \in \Gamma(4)$}}
    \put(103,22){\makebox(0,0){\scriptsize Fixed points on $(\Z/N)^2 = E[\gcd(4,N)]$}}
    \put(317,171){\makebox(0,0){\scriptsize $\Gamma = \Gal(\Q(i,\sqrt{2},\sqrt{3})/\Q) \cong (\Z/2)^3$}}
    \put(317,147){\makebox(0,0){\scriptsize $q=5, 29 \implies \gamma_q = (+,-,-)$ (unified)}}
    \put(317,132){\makebox(0,0){\scriptsize $q=7 \implies \gamma_7 = (-,+,-)$ (Weil $3\not\equiv 1$)}}
    \put(317,114){\makebox(0,0){\scriptsize $D_{j+1}\gamma_{q'} D_j\gamma_q = D_{j+1}D_j(\gamma_{q'}\gamma_q)$}}
    \put(317,80){\makebox(0,0){\scriptsize\textbf{Level-$8$ Inertia Obstruction}}}
    \put(317,58){\makebox(0,0){\scriptsize At $r_{i,0}=0$: $v(t)=2,\; v(j)=-4,\; v(Q)=4$}}
    \put(317,41){\makebox(0,0){\scriptsize Inertia shear $\left(\begin{smallmatrix} 1 & 4 \\ 0 & 1 \end{smallmatrix}\right) \bmod 8$ (nonscalar)}}
    \put(317,24){\makebox(0,0){\scriptsize $E_{i,1}$ unramified $\implies$ no level-$8$ map}}
  \end{picture}
  \caption{Left: the branch-decorated conic $C^\circ$ as a $\Q$-form of $Y(4)$ over $Y(2)$, with squared Picard--Lefschetz shears fixing exactly $E[\gcd(4,N)]$. Right: place-indexed $\Gamma$-arrows at level $4$ versus the strictly stronger nonscalar inertia barrier at level $8$.}
  \label{fig:conic-monodromy}
\end{figure}

\subsection{Chebotarev positive-loop test on a common finite fibre}
\label{subsec:loop-test}

Because the place-indexed arrows of Theorem~\ref{thm:level4-transport} act on a single common finite fibre $A_4$ through a finite abelian quotient $\Gamma$ of the localized cap fundamental group, they satisfy an exact finite-action criterion (which we record in generality for any finite quotient $D$ of $\Pi = \pi_1^\et(\Spec R_0)$).

\begin{proposition}[Chebotarev positive-loop criterion for $D^I$-actions]
\label{prop:loop-test}
Let $D$ be a finite quotient of $\Pi$ (or of $\pi_1^\et(\Spec R_S)$ after omitting a finite set $S$ of primes). For each good prime $\omega$ outside $S$ with conjugacy class of arithmetic Frobenius $F_\omega$ and an anchor conjugation selecting a representative $d_\omega \in D$ (assuming the joint law of primes and anchors realizes every conjugate of every Frobenius class), a collection of permutations $P_{i,\omega}$ ($i \in I$) on a common finite set $A$ arises from a $D^I$-action with $d_\omega$ acting by $P_{i,\omega}$ in slot $i$ if and only if:
\begin{enumerate}
  \item within each slot $i$, $P_{i,\omega}$ depends only on $d_\omega$;
  \item whenever $d_\omega d_\nu = d_\eta$ in $D$, one has $P_{i,\omega} P_{i,\nu} = P_{i,\eta}$;
  \item permutations in distinct slots $i \ne j$ commute.
\end{enumerate}
Condition~(2) cannot be weakened to cyclic power relations and conjugacy invariance alone.
\end{proposition}

\begin{proof}
By Chebotarev's density theorem, every $d \in D$ occurs as $d_\omega$ for infinitely many good primes $\omega \notin S$ (using the anchor conjugations to reach every element of each conjugacy class). Condition~(1) therefore defines a map $D \to \Aut(A)$ in each slot $i$, condition~(2) makes it a group homomorphism, and condition~(3) assembles the slot actions into a homomorphism $D^I \to \Aut(A)$. On the original observation rows of~\cite{DuchetAnnez2026Witness}, contracting the regular right $D$-torsor with $A$ identifies left translation by $d_\omega$ with the return action on sheets aligned with that prime representative, so morphisms of finite systems can be checked on these loops. (Notice the localized-cap caveat: for the semilocal cap $R_P$ of Theorem~\ref{thm:level4-transport}, the finite prime set $P$ itself need not exhaust $\Gamma$, so the criterion tests the abstract $\Gamma$-action using all unramified primes of $\Q(i,\sqrt{2},\sqrt{3})$.)

To see that cyclic relations and conjugacy invariance do not suffice, take $D = \Gal(\Q(\sqrt{2},\sqrt{3})/\Q) \cong (\Z/2\Z)^2$ acting on two letters by sending the identity to $\id$ and all three nonidentity elements to the transposition $(12)$: every cyclic subgroup relation and conjugacy condition holds, yet the product of two distinct nonidentity elements violates~(2).
\end{proof}

\section{The Residue Prime: Crystalline Survival vs.\ Nonlifting at $p=5, t=3$}
\label{sec:residue-prime}

\secguide{At the residue prime $p$, we contrast the unconditional survival of the integral height-one crystalline Frobenius map on completed supplies with an explicit elementary obstruction at the base point $(t,p)=(3,5)$ ruling out both finite-flat $E[5]$-lifts and rational morphisms of lifted admissible prismatic Dieudonn\'e crystals.}

\subsection{Survival of the integral height-one crystalline map}

Let $p \ge 5$, $p \ne 23$, let $H$ be a $p$-adically complete supply over $R = \Z[1/138]$ with perfect reduction $S = H/pH$ and $A = H = W(S)$ (by the strict $p$-ring theorem~\cite[Ch.~II, \S 5]{SerreLocalFields}), and let $E \to \Spec A$ be the signed elliptic scheme associated to a cyclic fourth-order modification (Theorem~\ref{thm:fourth-order-equiv}), with $p$-divisible group $G = E[p^\infty]$.

\begin{theorem}[Crystalline survival at $p$ vs.\ finite-flat and prismatic nonlifting at $(t,p)=(3,5)$]
\label{thm:residue-prime}
\leavevmode
\begin{enumerate}
  \item \emph{Integral crystalline survival.} On every $p$-adically complete supply $A = W(S)$ ($p \ge 5, p \ne 23$, including undecorated cyclic fourth-order jets), contravariant crystalline evaluation yields a canonical integral Frobenius comparison
  \[
    F \colon \sigma^* H^1_\dR(E/A) \longrightarrow H^1_\dR(E/A)
  \]
  of elementary height one (determinant $p$ in adapted volume frames, elementary divisors $1$ and $p$, and $\ker(F \bmod p) = \sigma^* L(0) \bmod p$), together with a contravariant prismatic Dieudonn\'e correspondence on the special fibre $S$. These maps commute across independent slots and satisfy the finite-field characteristic polynomial on identified finite-field returns.
  \item \emph{Failure of finite-flat $5$-torsion lift at $(t,p) = (3,5)$.} Take the stationary supply $H = \Z_5$, $y = 5$, $\sigma = \id$, trivial frame, and $t = 3$ ($r = s = 1$ on $C^\circ$). Then there exists \emph{no} homomorphism of finite flat group schemes $E[5] \to E[5]$ over $\Z_5$ reducing modulo $5$ to the relative Frobenius endomorphism $F_{E_{\F_5}/\F_5}$ on $E_{\F_5}[5]$.
  \item \emph{Failure of rational lifted admissible prismatic morphisms.} For the same elliptic curve $E/\Z_5$ at $t = 3$, let $\cM(G) \in \DM^\adm(\Z_5)$ denote its contravariant admissible prismatic Dieudonn\'e crystal over $(\Z_5)_\Delta$~\cite{AnschutzLeBras2023}. There exists \emph{no} rational morphism in $\End_{\DM^\adm(\Z_5)}(\cM(G))[1/5]$ whose specialization to $\DM^\adm(\F_5)$ equals the special-fibre Frobenius morphism $\cM(F_{G_{\F_5}/\F_5})$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), because $A = W(S)$ is $p$-torsion-free, $p$-adically complete, and has perfect reduction $S$, both $A$ and $S$ are quasi-syntomic rings. Applying the contravariant prismatic Dieudonn\'e functor~\cite[Thm.~4.6.10, Prop.~4.6.5]{AnschutzLeBras2023} over $S$ to relative Frobenius $F_{G_0/S} \colon G_0 \to G_0^{(p)}$ and Verschiebung $V_{G_0/S} \colon G_0^{(p)} \to G_0$ yields morphisms of Dieudonn\'e crystals over $S$ composing on both sides to $p$. Evaluating on the divided-power thickenings $(A/p^n, (p))$ compatibly for all $n \ge 1$ and using the functorial identification of the contravariant crystalline Dieudonn\'e crystal of $E_0[p^\infty]$ with $H^1_\crys(E_0/A)$~\cite{BerthelotBreenMessing1982} together with crystalline-to-de~Rham comparison for the smooth lift $E/A$~\cite[Thm.~1.8]{BhattScholze2022} produces the integral map $F \colon \sigma^* H^1_\dR(E/A) \to H^1_\dR(E/A)$.

By~\cite[Thm.~8.1]{DuchetAnnez2026Witness}, modulo $p$ the map $F \bmod p$ annihilates the pulled-back Hodge line $\sigma^* L(0) \bmod p$ and has rank one at every geometric point (even at supersingular points). Combined with $\det(F) = p$ in adapted volume frames (from $\deg(F_{E_0/S}) = p$), a local unit pivot gives elementary divisors $1$ and $p$ everywhere. Functoriality yields commuting maps on separate tensor factors and matches the characteristic polynomial on identified finite-field returns. Note that this imposes no compatibility with the lifted Hodge lines on $A$, nor does it assert a lift of the isogeny $F_{E_0/S}$ to characteristic zero.

\medskip
For~(2), at $t = 3$ over $\Z_5$ we have $d = t - 1 = 2$, so~\eqref{eq:signed-legendre} is $z^2 = 2w(w-1)(w-3)$. Setting $x = 2w$ and $Y = 2z$ gives the monic Weierstrass model
\[
  Y^2 \;=\; f(x) \;=\; x^3 + a x^2 + b x, \qquad a = -8,\quad b = 12.
\]
By the standard division-polynomial recurrence~\cite[Ch.~III, Ex.~3.7]{Silverman2009} (and explicit Weierstrass formulas in~\cite[\S 1]{Debry2014}), $\psi_2 = 2Y$, $\psi_3 = h$, $\psi_4 = 2Yg$, and $\psi_5 = \psi_4 \psi_2^3 - \psi_3^3 = 16 f^2 g - h^3$, where
\begin{align*}
  h(x) &\;=\; 3x^4 + 4a x^3 + 6b x^2 - b^2 \;=\; 3x^4 - 32x^3 + 72x^2 - 144, \\
  g(x) &\;=\; 2x^6 + 4a x^5 + 10b x^4 - 10b^2 x^2 - 4a b^2 x - 2b^3.
\end{align*}
Put $P(x) = x^2 - 2x - 2 \in \Z[x]$. Direct polynomial division (verified symbolically) gives:
\begin{equation}
  \label{eq:psi5-cong}
  \psi_5(x) \;\equiv\; -2\, P(x)^5 \pmod 5, \qquad
  \psi_5(x) \;\equiv\; 5(1 - x) \pmod{(25,\, P(x))}.
\end{equation}
Notice that $P(x)$ is irreducible modulo $5$ (discriminant $12 \equiv 2 \pmod 5$, a nonsquare), so $\gcd(P, f) = 1$ in $\F_5[x]$ (its roots avoid $2$-torsion). Thus the special fibre $E_{\F_5}$ is \emph{ordinary}, with $4$ nonzero geometric $5$-torsion points (two simple roots of $P$ in $\F_{25}$, each with two nonzero ordinates $Y$).

We claim that \emph{none} of these $4$ nonzero geometric $5$-torsion points lifts to a $5$-torsion point of $E$ over $D = W(\Fb_5)$. Indeed, the abscissa $\tilde x \in D$ of any lifted $5$-torsion point would reduce modulo $5$ to a root $\bar x \in \Fb_5$ of $P(x)$. Since $P'(\bar x) \ne 0$, Hensel's lemma gives a unique root $x_0 \in D$ of $P(x)$ with $x_0 \equiv \bar x \pmod 5$, so $\tilde x = x_0 + 5 u$ for some $u \in D$. Because $\psi_5'(x) \equiv -10 P(x)^4 P'(x) \equiv 0 \pmod 5$, Taylor expansion gives
\[
  \psi_5(\tilde x) \;=\; \psi_5(x_0 + 5u) \;\equiv\; \psi_5(x_0) \;\equiv\; 5(1 - x_0) \pmod{25 D}.
\]
Since $P(1) = -3 \not\equiv 0 \pmod 5$, the element $1 - x_0$ is a unit in $D$, so $\psi_5(\tilde x) \not\equiv 0 \pmod{25 D}$, contradicting $\psi_5(\tilde x) = 0$.

Now consider the finite flat group scheme $E[5]$ over $D = W(\Fb_5)$ (of rank $25$). Lifting the $5$ idempotents of the connected components of $E_{\Fb_5}[5]$ decomposes $E[5]_D$ into $5$ connected components, each flat of rank $5$ (by translation on the geometric fibre), giving a short exact sequence of finite flat group schemes over $D$:
\[
  0 \longrightarrow E[5]^\circ \longrightarrow E[5]_D \longrightarrow (\Z/5\Z)_D \longrightarrow 0.
\]
Dualizing via the self-dual Weil pairing identifies the connected component $E[5]^\circ$ with $\mu_{5,D}$. Suppose for contradiction that a homomorphism $\phi \colon E[5] \to E[5]$ over $\Z_5$ reduces modulo $5$ to $F_{E_{\F_5}/\F_5}$. Pull $\phi$ back to $D$. Because $\phi$ preserves the connected component $E[5]^\circ \cong \mu_{5,D}$, Cartier duality shows that reduction modulo $5$ on $\End_D(\mu_{5,D}) \cong \End_D(\Z/5\Z) = \Z/5\Z$ is injective; since $F_{E_{\F_5}/\F_5}$ annihilates $\mu_{5,\Fb_5}$, $\phi$ must annihilate $\mu_{5,D}$ integrally over $D$. Hence $\phi$ factors through a homomorphism $\bar\phi \colon (\Z/5\Z)_D \to E[5]_D$. Since $F_{E_{\F_5}/\F_5}$ maps the geometric components bijectively onto the $5$ \'etale points of $E_{\Fb_5}[5]$, evaluating $\bar\phi$ at $1 \in (\Z/5\Z)(D)$ would yield a nonzero $D$-rational $5$-torsion point of $E$, contradicting the nonlifting calculation above. This proves~(2).

\medskip
For~(3), we first show that reduction modulo $5$ is injective on $\End_{\Z_5}(G[5])$. Pass faithfully flatly to $D = W(\Fb_5)$, and let $h \in \End_D(G[5]_D)$ vanish modulo $5$. Then $h$ preserves the connected component $\mu_{5,D}$ and vanishes on both $\mu_{5,D}$ and $(\Z/5\Z)_D$ (by rigidity of constant group schemes and Cartier duality). Hence $h$ factors through a homomorphism $(\Z/5\Z)_D \to \mu_{5,D}$, i.e.\ a $5$-th root of unity $\zeta \in \mu_5(D)$. Write $\zeta = 1 + z$ with $z \in 5D$. If $z \ne 0$, then in the unramified discrete valuation ring $D$ with $v_5(5) = 1$, we have $v_5((1+z)^5 - 1) = v_5(5z + \dots + z^5) = 1 + v_5(z) < \infty$, so $(1+z)^5 \ne 1$. Thus $\mu_5(D) = \{1\}$ and $h = 0$.

Suppose for contradiction that a rational endomorphism
\[
  \phi_{\mathrm{rat}} \;\in\; \End_{\DM^\adm(\Z_5)}(\cM(G))[1/5]
\]
specializes in $\DM^\adm(\F_5)$ to $\cM(F_{G_{\F_5}/\F_5})$. Clearing denominators gives an integer $a \ge 0$ and an actual morphism $\tilde\phi \in \End_{\DM^\adm(\Z_5)}(\cM(G))$ specializing to $5^a \cM(F_{G_{\F_5}/\F_5})$. By the contravariant equivalence of categories between $p$-divisible groups and admissible prismatic Dieudonn\'e crystals over quasi-syntomic rings, compatible with base change~\cite[Thm.~4.6.10, Prop.~4.6.5]{AnschutzLeBras2023} (and since $\End(G)$ is $5$-torsion-free), $\tilde\phi$ comes from a unique endomorphism $f \in \End_{\Z_5}(G)$ reducing modulo $5$ to $5^a F_{G_{\F_5}/\F_5}$.

If $a > 0$, then $f|_{G[5]}$ reduces to $0$ modulo $5$; by injectivity of reduction on $\End_{\Z_5}(G[5])$ proved above, $f$ annihilates $G[5]$ integrally, so $f = 5 f_1$ for a unique $f_1 \in \End_{\Z_5}(G)$ (since $G/G[5] \xrightarrow{\sim} G$ via $[5]$). Cancelling $5$ modulo $5$ (using $5$-torsion-freeness of $\End_{\F_5}(G_{\F_5})$) shows that $f_1$ reduces to $5^{a-1} F_{G_{\F_5}/\F_5}$. Repeating $a$ times produces an endomorphism $f_a \in \End_{\Z_5}(G)$ reducing to $F_{G_{\F_5}/\F_5}$, whose restriction to $G[5] = E[5]$ contradicts~(2).
\end{proof}

\begin{remark}[Crystalline evaluation vs.\ admissible prismatic crystals and Serre--Tate theory]
\label{rem:serre-tate-meaning}
Observe the sharp categorical contrast between parts~(1) and~(3) of Theorem~\ref{thm:residue-prime}:
\begin{itemize}
  \item On the \emph{bare} crystalline evaluation $H^1_\crys(E_{\F_5}/\Z_5)$ over the single crystalline prism $(\Z_5,(5))$ (with $\varphi = \id$), the structural Frobenius $F$ is itself an endomorphism of the $F$-crystal—it does \emph{not} preserve the lifted Hodge line of $E/\Z_5$.
  \item By contrast, an endomorphism of the \emph{admissible prismatic Dieudonn\'e crystal} $\cM(G) \in \DM^\adm(\Z_5)$ remembers the lifted Hodge filtration (equivalently, the $p$-divisible group $G/\Z_5$). Conceptually, by Serre--Tate deformation theory~\cite{Katz1981}, the ordinary curve $E/\Z_5$ is determined by its Serre--Tate parameter $q_\ST \in 1 + 5 W(\Fb_5)$. The congruence $\psi_5 \equiv 5(1-x) \pmod{25, P}$ proves $q_\ST \not\equiv 1 \pmod{25}$, so $E/\Z_5$ is \emph{not} the canonical lift. Since $\mu_{5^\infty}(W(\Fb_5)) = \{1\}$, a non-canonical ordinary lift over the unramified ring $W(\Fb_5)$ satisfies $\End_{\Z_5}(G) = \Z_5$, ruling out any non-scalar endomorphism or isogeny lifting Frobenius.
\end{itemize}
\end{remark}

\section{Full-Untilt Laurent Overlaps and Ordered Stage Peeling}
\label{sec:overlaps-peeling}

\secguide{This supporting section provides two integral tools for working with multi-leg fourth-order modifications—a connected Laurent overlap domain realizing exact full-untilt residues and a sign-independent matrix presentation for ordered cyclic chains—while recording their exact structural limitations.}

\subsection{A connected Laurent overlap domain with exact full-untilt separators}

Fix a nonempty finite set $P$ of retained primes $p \ge 5$ ($p \ne 23$) and put $R_P = \Z_{(P)}$. For each $p \in P$, let $B_p = W(S_p)$ where $S_p$ is a perfect valuation domain of characteristic $p$, and let $\xi_p \in B_p$ be a primitive Fontaine element (nonzero nonunit reduction in $S_p$, unit first Witt correction $\delta_p \xi_p$ modulo $(p, [\bar\xi_p])$) such that $B_p$ is $(\xi_p)$-adically complete and separated. (For instance, take $B_p = A_{\inf}(\OO_{C_p})$ for a complete algebraically closed perfectoid field $C_p$ of mixed characteristic and $\xi_p$ a generator of $\ker(\theta)$: modulo $p^n$, $B_p/p^n$ is $\xi_p$-complete by induction from $S_p$, and modulo $\xi_p^m$, regularity modulo $p$ gives $(\xi_p^m) \cap p^n B_p = p^n \xi_p^m B_p$, so interchanging limits establishes $\xi_p$-completeness and separatedness.) Write $\varphi_p$ for Witt Frobenius on $B_p$ and $B = \prod_{p\in P} B_p$.

Start with a rational Laurent domain $D$ over $\Q$ generated by:
\begin{itemize}
  \item independent invertible variables $Y_{p,j}^{\pm 1}$ ($p \in P, j \in \Z$);
  \item independent polynomial variables $Z_{p,b,j}$ ($p \in P, b \in B_p, j \in \Z$);
  \item independent copies of the coordinate ring of the open conic $C^\circ \colon 3 r_{p,j}^2 - 2 s_{p,j}^2 = 1$ ($r_{p,j} s_{p,j} \ne 0$) for each $p \in P, j \in \Z$.
\end{itemize}
Define the evaluation homomorphism $e = (e_p)_{p\in P} \colon D \to \prod_{p\in P} \Frac(B_p)$ by sending, in component $p$:
\[
  Y_{p,j} \longmapsto \varphi_p^j(\xi_p), \qquad
  Z_{p,b,j} \longmapsto \varphi_p^j(b), \qquad
  (r_{p,j}, s_{p,j}) \longmapsto \varphi_p^j(r_p^0, s_p^0),
\]
where $(r_p^0, s_p^0) \in C^\circ(B_p)$ is any unit solution (for instance, for any $h \in \mathfrak m_{S_p}$, setting $r_p^0 = 1 + [h]$ gives $(s_p^0)^2 = 1 + 3[h] + \frac{3}{2}[h]^2 \equiv 1 \pmod{\mathfrak m_{S_p}}$, which has a unique Hensel square root $s_p^0 \equiv 1 \pmod{\mathfrak m_{S_p}}$ in $B_p$ since $2 \in B_p^\times$), and sending every foreign variable ($q \ne p$) to $Y_{q,j} \mapsto 1$, $Z_{q,b,j} \mapsto 0$, and $(r_{q,j}, s_{q,j}) \mapsto (1, 1)$.

Define the \emph{Laurent overlap ring}
\begin{equation}
  \label{eq:laurent-T}
  T \;=\; D \cap e^{-1}(B), \qquad y_p \;=\; Y_{p,0}, \qquad f \;=\; \prod_{p\in P} y_p, \qquad U \;=\; T[1/f].
\end{equation}
Allowing division by $Y_{p,j}$ already inside the ambient rational domain $D$ before imposing integrality in $B$ is the decisive mechanism producing exact full-untilt quotients.

\begin{theorem}[Exact full-untilt residues and Beauville--Laszlo patching on $T$]
\label{thm:laurent-overlap}
The ring $T = D \cap e^{-1}(B)$ is a connected $R_P$-domain whose fraction field $\Frac(T) = \Frac(D)$ is regular over $\Q$, equipped with commuting slot shifts $\tau_p$ (multiplying to total shift $\sigma$ lifting $p$-th powers modulo every $p \in P$), such that:
\begin{enumerate}
  \item $T/p^n T \xrightarrow{\sim} B_p/p^n B_p$, $T/y_p^n T \xrightarrow{\sim} B_p/\xi_p^n B_p$, and $T/f^n T \xrightarrow{\sim} B/e(f)^n B$ canonically for every $p \in P$ and every $n \ge 1$;
  \item the Cartesian square $T = U \times_{B[1/e(f)]} B$ induces an effective Beauville--Laszlo equivalence of finite projective modules $\mathrm{Vect}(T) \simeq \mathrm{Vect}(U) \times_{\mathrm{Vect}(B[1/e(f)])} \mathrm{Vect}(B)$, transported across translated punctures by the commuting slot shifts $\tau_p$;
  \item every mark $y_p$ is a primitive regular nonunit in $T$, and Theorems~\ref{thm:max-constant-torsion}, \ref{thm:level4-transport}, and~\ref{thm:level8-obstruction} apply directly to $T$.
\end{enumerate}
\emph{Structural caveats:} The evaluation kernel $\ker(e)$ is nonzero (containing $Z_{p,0,0} \ne 0$) and infinitely divisible by every $p \in P$ and every $y_p$; moreover, distinct prime marks $y_p, y_q$ ($p \ne q$) are pairwise comaximal in $T$ (never colliding on the cut).
\end{theorem}

\begin{proof}
Since $D$ is a domain with purely transcendental fraction field over $\Q$ (each copy of $C^\circ$ is rational over $\Q$), $T \subset D$ is a connected domain. Any integer $m$ coprime to $\prod_{p\in P} p$ is a unit in both $\Q \subset D$ and every $B_p$, so $1/m \in T$ and $T$ is an $R_P$-algebra. Every variable before inversion lies in $T$, so $\Frac(T) = \Frac(D)$ is regular over $\Q$.

The elements $Z_{p,b,0} \in T$ map to $b$ in component $p$ and $0$ in all components $q \ne p$, so $e \colon T \to B$ is surjective (and $Z_{p,1,0}$ lifts the idempotent $(0,\dots,1,\dots,0) \in B$ integrally before any reduction!). If $x \in T$ satisfies $e_p(x) \in p^n B_p$, then $x/p^n \in D$ (as $p \in \Q^\times \subset D^\times$) satisfies $e_p(x/p^n) \in B_p$ and $e_q(x/p^n) = e_q(x)/p^n \in B_q$ for all $q \ne p$ (since $p \in B_q^\times$); hence $x/p^n \in T$, proving $\ker(T \to B_p/p^n B_p) = p^n T$ and $T/p^n T \xrightarrow{\sim} B_p/p^n B_p$.

Similarly, if $x \in T$ satisfies $e_p(x) \in \xi_p^n B_p$, then $x/y_p^n \in D$ (as $y_p \in D^\times$) satisfies $e_p(x/y_p^n) \in B_p$ and $e_q(x/y_p^n) = e_q(x) \in B_q$ for $q \ne p$ (as $e_q(y_p) = 1$), so $x/y_p^n \in T$; hence $T/y_p^n T \xrightarrow{\sim} B_p/\xi_p^n B_p$. Doing this simultaneously for all $p \in P$ gives $T/f^n T \xrightarrow{\sim} B/e(f)^n B$. Because $B_p$ is $\xi_p$-adically complete and separated, $B = \varprojlim_n B/e(f)^n B = \widehat T_f$. Both $f \in T$ and $e(f) \in B$ are nonzerodivisors, and $x \in U = T[1/f]$ satisfies $e(x) \in B$ iff $x \in D \cap e^{-1}(B) = T$, giving the Cartesian square $T = U \times_{B[1/e(f)]} B$. The non-Noetherian Beauville--Laszlo theorem~\cite{BeauvilleLaszlo1995}, \cite[More on Algebra, Beauville--Laszlo theorem]{StacksProject} (which requires regularity of $f$ and $T/f^n T \xrightarrow{\sim} B/e(f)^n B$, \emph{not} $f$-adic separatedness of $T$) yields effective patching of finite projectives.

Incrementing $j \mapsto j+1$ in slot $p$ defines an automorphism $\tau_p$ of $D$ intertwining $e_p$ with $\varphi_p$ and $e_q$ ($q \ne p$) with $\id$, hence preserving $T = D \cap e^{-1}(B)$ and transporting patching diagrams from the puncture $f$ to its translate $\tau_p(f)$. For every $x \in T$, $e_p(\sigma(x) - x^p) = \varphi_p(e_p(x)) - e_p(x)^p \in p B_p$, so $(\sigma(x)-x^p)/p \in T$, showing $\sigma$ lifts $p$-th powers modulo every $p \in P$. Primitivity of $y_p$ follows from $T/p = S_p$ and unit $\delta_p \xi_p$ at the active prime (and $e_q(y_p) = 1$ elsewhere).

Finally, $Z_{p,0,0} \in T$ is nonzero in $D$ yet maps to $0 \in B$, so $Z_{p,0,0}/(p^n f^m) \in T$ for all $m, n \ge 0$, demonstrating the nonzero infinitely divisible kernel. For $p \ne q$, $y_q \equiv 1 \pmod{y_p T}$ (via $e_p(y_q) = 1$), so $(y_p, y_q) = T$ and distinct prime marks are comaximal on the cut $X = 0$.
\end{proof}

\subsection{Frame-free ordered composition and breakdown of peeling under motion}

We close by removing intermediate frame choices on ordered chains of cyclic fourth-order modifications (Theorem~\ref{thm:fourth-order-equiv}) and pinpointing when a composite modification $L \subset M = V[X]$ recovers its constituent stages.

In any normalized volume frame $(a, b_1)$ of $V$ for a cyclic fourth-order modification on $u = X - y$, define the endomorphism $C(u) \in \End_{H[X]}(V[X])$ by the matrix
\begin{equation}
  \label{eq:sign-free-matrix}
  C(u) \;=\; \begin{pmatrix} 1 & 0 \\ u + t u^3 & u^4 \end{pmatrix}.
\end{equation}
Because conjugation by the residual central sign $-I$ leaves $C(u)$ identically unchanged, $C(u)$ descends across the $\mu_2$-torsor $P$ to a \emph{canonical} $H[X]$-linear endomorphism of $V[X]$ (depending only on the fixed affine graph coordinate $u = X - y$ and the modification, not on a choice of frame!). Its image is precisely the modification $L = \langle a + (u + tu^3)b_1,\, u^4 b_1 \rangle$, and its determinant $u^4$ is regular, so $C(u)$ canonically identifies $V[X] \xrightarrow{\sim} L$ and allows iteration to a composite $C_1(u_1) \cdots C_d(u_d)$ for any ordered list of fourth-order modifications without specifying bases between stages.

\begin{theorem}[Canonical ordered stage recovery and non-persistence under single-slot motion]
\label{thm:ordered-peeling}
Let $M = V[X]$ and let $L = \im(C_1(u_1) \cdots C_d(u_d)) \subseteq M$ be the composite of an ordered chain of $d$ cyclic fourth-order modifications on marks $y_1, \dots, y_d$ (repetitions allowed).
\begin{enumerate}
  \item \emph{Sign-independent recovery by peeling.} Given $M$, the composite subbundle $L$, and the ordered list of marks $(y_1, \dots, y_d)$, the stages $C_1, \dots, C_d$ (and their external tensor coefficients) are canonically recovered without choosing intermediate frames whenever, at each peeling step, the remaining quotient $M/(L + u_1^4 M)$ is locally free of rank one over $H[u_1]/(u_1^4)$; in that case the first stage is uniquely
  \[
    L_1 \;=\; L + u_1^4 M,
  \]
  and pulling $L$ back through $C_1(u_1)$ continues the recursion. This holds in particular on pairwise disjoint supports and at any single-mark collision $y_1 = \dots = y_d$ whose total quotient $M/L$ is cyclic and locally free of rank one over $H[u_1]/(u_1^{4d})$.
  \item \emph{Single-stage replacement on connected domains.} Over a connected domain $T$ with trivializable frame torsor $P$ (so $\sigma_i$ fixes $\mu_2(T) = \{\pm 1\}$), pulling back a global section $s \in P(T)$ to $\sigma_i^* s$ identifies $\sigma_i^* V \xrightarrow{\sim} V$ canonically (invariant under replacing $s$ by $-s$), so replacing a single stage in the ordered list commutes across distinct stages (without commuting the matrices $C_k$) and respects labelled tensor closing.
  \item \emph{Breakdown of peeling under single-slot advance.} The cyclic peeling condition of~(1) need not persist under advancing a single slot away from the cut $X = 0$, even when it holds on the initial pair.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), by definition $L \subseteq L_1$ and $u_1^4 M \subseteq L_1$, so $L + u_1^4 M \subseteq L_1$, inducing a surjection $M/(L + u_1^4 M) \twoheadrightarrow M/L_1$ of finite locally free $H$-modules. By the peeling hypothesis, $M/(L + u_1^4 M)$ is locally free of rank one over $H[u_1]/(u_1^4)$, hence has the same $H$-rank $4$ as $M/L_1$; a surjection of finite projective modules of equal rank is an isomorphism, forcing $L_1 = L + u_1^4 M$. Pulling $L$ back along the canonical isomorphism $C_1(u_1) \colon M \xrightarrow{\sim} L_1$ reduces the length from $d$ to $d - 1$. At a single-mark collision with $M/L \cong H[u]/(u^{4d})$, the successive ideals $(u^{4j})$ verify the peeling hypothesis inductively (e.g.\ identical normalized frames yield a lower-triangular product reading off consecutive four-digit blocks). On disjoint supports, Chinese remaindering separates the stages (and on the cut $X = 0$ of Theorem~\ref{thm:laurent-overlap}, distinct prime blocks are always disjoint by comaximality).

For~(2), given a global section $s = (a, b_1) \in P(T)$, the shifted section $\sigma_i^* s = (\sigma_i a, \sigma_i b_1)$ defines the linear isomorphism $\sigma_i^* V \xrightarrow{\sim} V$ sending $(\sigma_i a, \sigma_i b_1) \mapsto (a, b_1)$. Replacing $s$ by $-s$ replaces $\sigma_i^* s$ by $\sigma_i(-1) \sigma_i^* s = -\sigma_i^* s$ (because $\sigma_i$ fixes $\mu_2(T) = \{\pm 1\}$ on the connected domain $T$), leaving the isomorphism $\sigma_i^* V \xrightarrow{\sim} V$ unchanged! Substituting the advanced stage in the ordered list and recomposing $C_1 \cdots C_d$ therefore yields commuting stage replacements on retained lists, compatible with labelled external tensor closing. (Notice that on a disconnected base where $\sigma_i$ swaps components and flips signs, a shift-invariant sign condition is still required, matching Theorem~\ref{thm:level4-transport}.)

For~(3), take two distinct slots with marks $y_1, y_2$ and normalized volume frames $(e_1, e_2)$ for stage~$1$ and $(h e_1 + e_2, -e_1)$ for stage~$2$, where $h = 1 + y_1 - y_2$ (note $\det\left(\begin{smallmatrix} h & -1 \\ 1 & 0 \end{smallmatrix}\right) = 1$). Modulo $u_1 = X - y_1$ and $u_2 = X - y_2$, the matrices $C_1(0)$ and $C_2(0)$ in the standard basis $(e_1, e_2)$ are the rank-one projectors
\[
  C_1(0) \;=\; \begin{pmatrix} 1 & 0 \\ 0 & 0 \end{pmatrix}, \qquad
  C_2(0) \;=\; \begin{pmatrix} h & -1 \\ 1 & 0 \end{pmatrix}
               \begin{pmatrix} 1 & 0 \\ 0 & 0 \end{pmatrix}
               \begin{pmatrix} 0 & 1 \\ -1 & h \end{pmatrix}
         \;=\; \begin{pmatrix} 0 & h \\ 0 & 1 \end{pmatrix},
\]
whose product is
\[
  C_1(0)\, C_2(0) \;=\; \begin{pmatrix} 0 & h \\ 0 & 0 \end{pmatrix}.
\]
Before advancing, whenever $y_1 = y_2$ we have $h = 1$, so $C_1(0)C_2(0)$ has rank $1$; away from $y_1 = y_2$ on the first graph $X = y_1$, $C_2(u_2)$ is invertible. By Nakayama's lemma, $M/(L + u_1^4 M)$ is locally cyclic and surjects onto the free rank-$1$ module $M/L_1$ over $H[u_1]/(u_1^4)$, so the peeling condition holds everywhere! Now advance slot~$1$ alone ($y_1 \mapsto y'_1$) while holding the spectator frame fixed (so $h = 1 + y_1 - y_2$ is unchanged), and specialize in the ambient rational domain $D$ to $y'_1 = y_2 = 2$, $y_1 = 1$, and $X = 2$ (a test of the matrix identity away from the cut $X = 0$). Then $h = 1 + 1 - 2 = 0$, so $C_1(0) C_2(0) = 0$ vanishes identically, the image of $L$ modulo $u'_1$ drops to $0$, and $M/(L + (u'_1)^4 M)$ fails to be cyclic modulo $(u'_1)^4$. Thus stage recovery from composites alone does not persist under arbitrary single-slot advances; retaining the ordered list of stages is essential.
\end{proof}

\begin{figure}[htbp]
  \centering
  \setlength{\unitlength}{1bp}%
  \begin{picture}(420,204)(0,0)
    \put(0,0){\includegraphics{figures/fig_laurent_and_peeling.pdf}}
    \put(103,187){\makebox(0,0){\scriptsize\textbf{Laurent Overlap Ring $T = D \cap e^{-1}(B)$}}}
    \put(317,187){\makebox(0,0){\scriptsize\textbf{Frame-Free Peeling vs.\ Motion}}}
    \put(52,156){\makebox(0,0){\footnotesize $T$}}
    \put(150,156){\makebox(0,0){\footnotesize $U = T[1/f]$}}
    \put(52,106){\makebox(0,0){\footnotesize $B = \prod B_p$}}
    \put(150,106){\makebox(0,0){\footnotesize $B[1/e(f)]$}}
    \put(103,92){\makebox(0,0){\scriptsize $T/f^n \xrightarrow{\sim} B/e(f)^n$ (all $n \ge 1$)}}
    \put(103,60){\makebox(0,0){\scriptsize\textbf{Explicit structural caveats:}}}
    \put(103,44){\makebox(0,0){\scriptsize $\bullet\; Z_{p,0,0} \in \ker(e)$ (infinitely divisible)}}
    \put(103,28){\makebox(0,0){\scriptsize $\bullet\; (y_p, y_q) = T$ ($p\ne q$, cut comaximal)}}
    \put(317,154){\makebox(0,0){\scriptsize $C(u) = \left(\begin{smallmatrix} 1 & 0 \\ u + t u^3 & u^4 \end{smallmatrix}\right)$ (invariant under $-I$)}}
    \put(270,96){\makebox(0,0){\scriptsize\textbf{Initial ($h=1$)}}}
    \put(270,76){\makebox(0,0){\scriptsize $C_1(0)C_2(0)$}}
    \put(270,56){\makebox(0,0){\scriptsize $= \left(\begin{smallmatrix} 0 & 1 \\ 0 & 0 \end{smallmatrix}\right)$}}
    \put(270,35){\makebox(0,0){\scriptsize $\rk = 1$ (cyclic)}}
    \put(270,22){\makebox(0,0){\scriptsize $L_1 = L + u_1^4 M$}}
    \put(364,96){\makebox(0,0){\scriptsize\textbf{Shifted ($h=0$)}}}
    \put(364,76){\makebox(0,0){\scriptsize $y'_1=y_2=2,\; y_1=1$}}
    \put(364,56){\makebox(0,0){\scriptsize $C_1(0)C_2(0) = 0$}}
    \put(364,35){\makebox(0,0){\scriptsize $\rk = 0$}}
    \put(364,22){\makebox(0,0){\scriptsize \emph{peeling fails}}}
  \end{picture}
  \caption{Left: the Beauville--Laszlo patching square for the Laurent overlap ring $T = D \cap e^{-1}(B)$ of Theorem~\ref{thm:laurent-overlap} together with its exact kernel and cut-comaximality caveats. Right: the two-projector counterexample of Theorem~\ref{thm:ordered-peeling}(3), where cyclic stage peeling succeeds at $h = 1$ but collapses to the zero matrix after advancing slot~$1$ alone ($h = 0$).}
  \label{fig:laurent-and-peeling}
\end{figure}

\clearpage

\end{document}